\documentclass[10pt,reqno]{amsart}
\usepackage[a4paper,textwidth=167mm,textheight=253mm,headheight=14pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Nested cycles and their extremal graphs},
 pdfauthor={Bo Ning and Jing Zeng},
 pdfsubject={A proposed proof of the Chen--Erdos--Staton conjecture}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}{Claim}
\newcommand{\proofmark}{\hfill\ensuremath{\blacksquare}}
\newenvironment{claimproof}{\begin{proof}[Proof of Claim~\theclaim]}{\end{proof}}
\numberwithin{equation}{section}
\newcommand{\inc}{\operatorname{inc}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\Int}{\operatorname{Int}}

\title{Nested cycles and their extremal graphs}
\author{Bo Ning}
\author{Jing Zeng}
\thanks{\textsc{Bo Ning.} College of Computer Science \& College of Cryptology and Cyber Science,\newline
Nankai University, Tianjin 300350, P.R. China.
\href{mailto:bo.ning@nankai.edu.cn}{\texttt{bo.ning@nankai.edu.cn}}}
\thanks{\textsc{Jing Zeng.} College of Cryptology and Cyber Science,\newline
Nankai University, Tianjin 300350, P.R. China.
\href{mailto:jingzeng@mail.nankai.edu.cn}{\texttt{jingzeng@mail.nankai.edu.cn}}}
\thanks{This research was supported in part by the National Natural Science Foundation of China
(Grant No.~12371350) and the Fundamental Research Funds for the Central Universities, Nankai University
(Grant No.~63263259).}
\date{23 December 2026. Research draft for verification}
\begin{document}
\begin{abstract}
Two edge-disjoint cycles are nested if the vertex set of one is contained
in that of the other. In 1975 Erd\H{o}s asked how many edges in a graph
of order $n$ force two nested cycles. We propose a proof of the conjecture
of Chen, Erd\H{o}s and Staton that the answer is $3n-6$ for every $n\ge6$.
We also give a characterization of the extremal graphs. For $n\ge7$ the
only such graph is the join of a three-vertex path and an independent set
of order $n-3$. For $n=6$ there is one further graph, $K_2\vee(2K_2)$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How many edges in a graph of order $n$ force a cycle whose chords
contain a cycle? Equivalently, we ask for two cycles $C$ and $D$ such that
\[
                 E(C)\cap E(D)=\varnothing
          \qquad\text{and}\qquad V(D)\subseteq V(C).
\]
Following Bollob\'as, we call such cycles \emph{nested} and say that
$C$ \emph{encloses} $D$. We allow equality of the two vertex sets.
There is no restriction on the order in which the vertices of $D$
occur on $C$. All graphs considered here are finite, simple and undirected.

In his paper for the Fifth British Combinatorial Conference, held in
Aberdeen in 1975, Erd\H{o}s~\cite[Problem~29, p.~191]{E} asked three
related questions. In his notation, $f_1(n)$ is the least integer $m$
such that every graph on $n$ vertices with at least $m$ edges contains
two nested cycles. For $f_2(n)$ he required the two vertex sets to be
equal. For $f_3(n)$ he required the vertices of $D$ to occur on $C$
in their cyclic order on $D$, up to reversal. In connection with the
first question, Erd\H{o}s recalled a theorem of P\'osa that, for $n\ge4$, $2n-3$
edges suffice to force a cycle with a chord, and suggested that a
refinement of P\'osa's argument might give a linear bound for $f_1(n)$.

Bollob\'as~\cite{B} obtained such a bound in a paper in the proceedings
of the 1976 Orsay colloquium. In fact, he proved the following stronger
statement, which also appears in his book
\emph{Extremal Graph Theory}~\cite[Chapter~VII, Theorem~3.11]{Book}.
If $G$ has order $n\ge7$ and at least $7n-30$ edges, then for any
given vertex $x$ of $G$ there are nested cycles $C,D$ with $x\notin V(D)$.
The role of $x$ in his proof is worth noting. If some neighbour $y$
of $x$ has at most six neighbours in $N_G(x)$, then contracting $xy$
costs at most seven edges. The inner cycle obtained by induction avoids
the contracted vertex, so one need only lift the outer cycle. Otherwise
$G[N_G(x)]$ has minimum degree at least seven. Bollob\'as showed that
it contains an edge-disjoint path and cycle such that the path contains
all vertices of the cycle~\cite[Chapter~VII, Lemma~3.10]{Book}.
Closing the path through $x$ gives the desired outer cycle.

Bollob\'as also conjectured that for every positive integer $k$ there
is a constant $c_k$ such that every graph of order $n$ with at least
$c_kn$ edges contains $k$ pairwise edge-disjoint cycles $C_1,\ldots,C_k$
with $V(C_1)\supseteq\cdots\supseteq V(C_k)$
\cite[Chapter~VII, Conjecture~17]{Book}.
In 1996 Chen, Erd\H{o}s and Staton~\cite[Theorem~2]{CES} proved the
conjecture. More precisely, let $d_1=2$ and $d_{k+1}=6d_k-6$. They
proved that minimum degree at least $d_k$ suffices. Their proof
proceeds by finding the outermost cycle first. For $d\ge5$, they
showed that a graph of minimum degree at least $d$ contains a cycle
$C$ for which the graph formed by the chords of $C$ has a nonempty
subgraph of minimum degree at least $1+d/6$~\cite[Lemma~2]{CES}.
Taking $d=d_{k+1}$ leaves minimum degree at least $d_k$ for the
remaining $k$ cycles. In terms of the number of edges their result
gives the sufficient condition
\[
            e(G)\ge (d_k-1)n-\binom{d_k}{2}+1
                  \qquad(n\ge d_k+1)
\]
by successively deleting vertices of degree less than $d_k$.
In particular, minimum degree six suffices for two nested cycles.

For the original question of Erd\H{o}s, Chen, Erd\H{o}s and
Staton~\cite[Section~III]{CES} obtained
\[
                       3n-6\le f_1(n)\le 5n-22
                       \qquad(n\ge8).
\]
The upper bound follows by deleting vertices of degree at most five
until either the minimum degree is at least six or only eight vertices
remain. In the latter
case there are still at least eighteen edges, the threshold at order eight. For the lower bound, let $P_3$ denote a path on three vertices
and let $\vee$ denote the join of two graphs. Consider
\[
                       F_n=P_3\vee\overline K_{n-3}.
\]
We have $e(F_n)=3(n-3)+2=3n-7$. Since each vertex of the inner
cycle belongs to both cycles, it has degree at least four. In $F_n$
all such vertices lie on the original path. Thus $F_n$ contains no
two nested cycles.

Chen, Erd\H{o}s and Staton determined $f_1(n)$ for $5\le n\le8$.
They found that $f_1(5)=10$ and $f_1(n)=3n-6$ for $6\le n\le8$,
and suggested that the latter equality holds for every $n\ge6$.
They further observed that it would suffice to prove that every
graph of minimum degree at least four contains two nested cycles.
Indeed, deleting a vertex of degree at most three preserves the
inequality $e(G)\ge3|V(G)|-6$, and we can stop when six
vertices remain or the minimum degree is at least four.

In this paper we consider the exact value of $f_1(n)$ together with
the corresponding extremal problem. Our main result is the following.

\begin{theorem}\label{thm:ces}
Let $G$ be a graph of order $n\ge6$ containing no two nested cycles.
Then $e(G)\le 3n-7$. Equality holds if and only if $G\cong F_n$ or
$n=6$ and $G\cong L_6$, where $L_6=K_2\vee(2K_2)$.
\end{theorem}

The graph $L_6$ has eleven edges and only two vertices of degree at
least four. Thus both examples in Theorem~\ref{thm:ces} are necessary.
In particular, $f_1(n)=3n-6$ for $n\ge6$, and $F_n$ is the unique
extremal graph for $n\ge7$.

The equality assertion gives a little more for the version of
Bollob\'as with a prescribed vertex. He observed that $4n-13$ edges
do not suffice~\cite[Chapter~VII, Exercise~16]{Book}. To see this,
take $K_{4,n-4}$ with parts $A,B$, choose $x\in A$ and join $x$ to
the other three vertices of $A$. An inner cycle avoiding $x$ alternates
between $A$ and $B$. At each of its vertices in $B$ the outer cycle
must use the edge to $x$. Hence the inner cycle uses exactly two
vertices of $B$. At both, the outer cycle must use the same two
vertices of $A$ complementary to those on the inner cycle. This
forces an outer four-cycle missing two vertices of the inner cycle.

\begin{corollary}\label{cor:root}
Let $G$ have order $n\ge7$ and at least $4n-11$ edges. For every
$x\in V(G)$ there are nested cycles $C,D$ in $G$ with $x\notin V(D)$.
\end{corollary}
\begin{proof}
We have $e(G-x)\ge3(n-1)-7$. By Theorem~\ref{thm:ces} we may
assume equality, $d_G(x)=n-1$ and $G-x\cong F_{n-1}$ or $L_6$.
In $F_{n-1}$ let $abc$ be the path and let $u,v,w$ be distinct
vertices of the independent set. Then $xucvawbx$ encloses $abua$.
In $L_6$ let $a,b$ be the universal vertices and $uc,vw$ the other
two edges outside $\{a,b\}$. Then $xucavbx$ encloses $abua$.
\end{proof}

Thus the threshold for the problem with a prescribed vertex is
either $4n-12$ or $4n-11$. It would be interesting to determine
which of the two values is attained.

We conclude the introduction with the other two questions of Erd\H{o}s. For nested cycles
with the same cyclic order on the inner vertex set,
Gil Fern\'andez, Kim, Kim and Liu~\cite{GKKL} proved that
$f_3(n)=O(n)$. Requiring equal vertex sets has a different effect.
The union of two such edge-disjoint cycles is $4$-regular, so the
construction of Pyber, R\"odl and Szemer\'edi~\cite{PRS} gives
$f_2(n)=\Omega(n\log\log n)$. Chakraborti, Janzer, Methuku and
Montgomery~\cite{CJMM} proved that $f_2(n)=O(n(\log n)^t)$ for an
absolute constant $t$. A recent preprint of Wang and Yu~\cite{WY}
reports the matching upper bound $O(n\log\log n)$.

\section{Sketch of the proof}\label{sec:sketch}

Fix a cycle $D$ in $G$. To enclose $D$ it suffices to find a cycle
through $V(D)$ in $G-E(D)$. Even when $G$ is highly connected, the
deletion of $E(D)$ may separate vertices of $D$. We first explain
how this difficulty leads to the choice of the inner cycle.

Suppose that $G$ is a smallest counterexample to Theorem~\ref{thm:ces}.
The equality statement is useful already at this point. A proper
induced subgraph on $w\ge6$ vertices with $3w-7$ edges would be one
of the two examples in the theorem. A path leaving such a subgraph
at a vertex of degree three and returning to it gives two nested
cycles. It follows that every such subgraph has at most $3w-8$
edges. Equivalently, deleting any $d$ vertices, leaving at least six,
costs at least $3d+1$ edges.

Consider first a triangle. If the three vertices do not lie on a
cycle after its edges are deleted, a small cut forces two of them
to have degree four and the same three neighbours outside the pair.
Delete the pair and record its three neighbours as a set of weight
one. This preserves the difference between three times the order
and the number of edges, since we have removed two vertices and
replaced seven edges by one set. A similar argument for a four-cycle
gives two opposite vertices of degree four having the same neighbours.
Here there may be two or three vertices with the same neighbourhood.
If there are $i$ of them, deleting them removes $4i$ edges, so we
give their common neighbourhood weight $i$.

We are thus led to a family of sets in which two sets have at most
one point in common. We seek a shortest Berge cycle, that is, a
cyclic sequence of distinct points joined successively by distinct
sets. The two points used in a set specify how the inner cycle
passes through the corresponding part of $G$. The remaining points
of the set give some freedom in choosing the outer cycle. For example,
if $a,b,c$ are the common neighbours of a deleted pair $u,v$, we
may use $aub$ on the inner cycle and $avuc$ on the outer one.
These two paths have no common edge, and the second visits the
vertex $u$ required by the first. The analogous choices for sets of
order four are given in Table~\ref{tab:lift}.

Claims~\ref{cl:letters}--\ref{cl:proj} exclude Berge cycles of lengths three and four. We then have a
system on $h\ge14$ points of total weight at least $3h-14$.
For a shortest Berge cycle of length $g$, the problem of finding
the outer cycle now amounts to putting specified vertices and edges
on a common cycle. At lengths five and six we first put a proper
subset of the requirements on a cycle and insert the remaining ones
successively. If an insertion fails, the component containing the
omitted vertex has few neighbours on a suitably chosen cycle.

For larger $g$ we replace the requirements by a matching and cover
the matching by as few disjoint paths as possible. Rotating these
paths gives a set of possible ends. The bound on its neighbourhood
in Lemma~\ref{lem:trap} gives a separation. The same two estimates
apply to this separation and to those obtained by unsuccessful
insertions. Minimality bounds the order of one side from above,
whereas the girth and the weight lost on deleting its interior
give a lower bound. To obtain the latter, we replace each set by
a tree, distributing the degrees so as to preserve the minimum degree
on the interior (Lemma~\ref{lem:tree-block}).

Claims~\ref{cl:cut6}--\ref{cl:onemark} deal with $g=5,6$ and
Claims~\ref{cl:bound78}--\ref{cl:active78} with $g=7,8$. We allow a
small increase in the difference between three times the order and
the total weight. At the end we obtain a system of Berge girth at
least nine for which this difference is at most $57$. Claim~\ref{cl:allnine} gives a lower
bound of $9g$ for this difference when the Berge girth is at least
$g\ge9$ and the order is at least $7g$. This is the final contradiction.

\section{Some useful lemmas}\label{sec:lemmas}

For a graph $G$ we write $v(G)=|V(G)|$ and $e(G)=|E(G)|$. For
$D\subseteq V(G)$, let $\partial_G D$ be the set of vertices outside
$D$ with a neighbour in $D$, and put $\inc_G(D)=e(G)-e(G-D)$.
Both sides of a separation include the separator. The \emph{interior}
of a side is the set of its vertices outside the separator.
An exterior path of a subgraph has distinct ends in the subgraph
and all its internal vertices outside it. We often specify a cycle by
listing its vertices in cyclic order, omitting the repeated end. We write
$C/D$ to indicate that $C$ encloses $D$. On an oriented cycle,
$[p,q]$ denotes the arc from $p$ to $q$, with parentheses in
place of brackets when an end is omitted.

We start with a property of the two examples in Theorem~\ref{thm:ces}.

\begin{lemma}\label{lem:six}
A graph of order six with at least eleven edges contains two nested
cycles unless it is isomorphic to $F_6$ or $L_6$. In any graph
containing no nested pair, every copy of $F_m$ $(m\ge6)$ or $L_6$
is induced. Moreover, no exterior path of length at least two has
an end of degree three in the copy.
\end{lemma}
\begin{proof}
Suppose first that $G$ has six vertices and eleven edges. An isolated
vertex is impossible and a leaf leaves a $K_5$, which is the union of
two edge-disjoint pentagons. If $N_G(v)=\{a,b\}$, then $G-v$ has
vertex set $\{a,b,u,x,y\}$ and misses just one edge. If $ab$ is
missing, we have a subdivision of $K_5$ and take as outer cycle the
pentagon using $ab$, with $ab$ replaced by $avb$. If $au$ or $uy$
is missing, we have $avbxuy/axyb$ or $avbuxy/abx$, respectively.
These possibilities exhaust the case $d(v)=2$.

We may therefore assume $\Delta(\overline G)\le2$. If the four
edges of $\overline G$ contain a cycle, they form a triangle and
a disjoint edge, or a four-cycle. These give $F_6$ and $L_6$.
Otherwise $\overline G$ consists of two paths, possibly one trivial.
Up to symmetry, it is obtained from the path $123456$ by deleting
$12$, $23$ or $34$. In the three cases we have, respectively,
\[
           136425/126,\qquad 135246/236,\qquad 142635/1346.
\]
If $G$ has twelve edges and a vertex of degree at most three,
delete an edge at a vertex of minimum degree. The remaining graph
has minimum degree at most two. Otherwise the three missing edges
form a matching. Delete an edge joining two of these pairs, so the
complement is a forest. In either case the preceding argument applies.
This also deals with more than twelve edges.

Any two vertices of $F_m$ belong to a copy of $F_6$. Thus an extra
edge in either example gives a graph with twelve edges on six
vertices. For the last assertion it likewise suffices to consider
$F_6,L_6$. Let $P$ start at $x$ of degree three in the copy.
Write $a,b,c$ for its neighbours and $u,v$ for its nonneighbours,
where $ab$ is an edge and $a,b$ are universal in $L_6$.
If $P$ ends at $u$, take $b$ universal and use $xPuavbc/xab$.
If the other end has degree at least four, call it $a$ and use
$xPaubvc/xab$ in $F_6$ or $xPauvbc/xab$ in $L_6$. In the remaining
case $x,c$ are mates in $L_6$ and $P$ ends at $c$. Now $xPcbuva$
encloses $xcab$.
\end{proof}

\begin{corollary}\label{cor:degen}
If $G$ is a $3$-degenerate graph of order $n\ge6$ containing no
nested pair, then $e(G)\le3n-7$, with equality precisely for $F_n$
and, when $n=6$, also for $L_6$.
\end{corollary}
\begin{proof}
The case $n=6$ follows from Lemma~\ref{lem:six}. For $n>6$ delete
a vertex $v$ of degree at most three and apply induction. Equality
requires $d(v)=3$ and equality for $G-v$. By Lemma~\ref{lem:six}
no neighbour of $v$ has degree three in $G-v$, since it would be
an end of an exterior path through $v$. Thus $G-v$ is $F_{n-1}$
and $v$ is adjacent to the three vertices of its path.
\end{proof}

We next give several results on cycles through prescribed vertices
and edges. We use the fan form of Menger's theorem. An $s$-fan from
$x$ to a subgraph $K$ consists of $s$ paths meeting only at $x$,
each ending at its first vertex in $K$.

\begin{lemma}\label{lem:three-edges}
Let three distinct elements of $V(G)\cup E(G)$ be given in a
$3$-connected graph $G$. If all three are edges, assume that they
have no common end and their deletion leaves $G$ connected.
Then some cycle contains all three elements.
\end{lemma}
\begin{proof}
If one prescribed element is a vertex $x$, take a cycle containing
the other two by $2$-connectivity. If it misses $x$, take a three-fan
from $x$ to the cycle. One of the three arcs between consecutive
ends of the fan can be replaced by the corresponding two paths of
the fan without losing either prescription.

For three independent edges this is a result of
Lov\'asz~\cite[Exercise~6.67]{Lov}. If two edges meet at $v$, join
their other ends through the third edge in the $2$-connected graph
$G-v$ and close the path through $v$.
\end{proof}

We often apply this lemma after suppressing an independent set of
vertices of degree two in a $2$-connected graph. If each two-cut
isolates just one such vertex and at least four vertices remain,
the resulting graph is $3$-connected. Indeed, a cut separating
surviving vertices would separate them before suppression. When
simplifying parallel edges we retain a prescribed edge if present.

\begin{lemma}\label{lem:fourprescribed}
Let $M$ be a matching of size four in a graph $F$. If no set of
at most three vertices separates two surviving ends of $M$, then
some cycle of $F$ contains $M$.
\end{lemma}
\begin{proof}
Use the eight ends of $M$ as the root set in the rooted minor
theorem of B\"ohme, Harant, Kriesell, Mohr and Schmidt~\cite[Theorem~3(i)
of the preprint]{BHKMS}. We obtain a $4$-connected minor with the
eight ends in distinct branch sets. Keep the original matching edges
as representatives of the corresponding adjacencies, adding any
missing adjacency. By the theorem of P.\,L.~Erd\H{o}s
and Gy\H{o}ri~\cite{EG} there is a cycle containing all four edges
in this minor. In each branch set it visits, join the ends of its two
incident edges by a path, possibly trivial. This gives the desired
cycle in $F$.
\end{proof}

\begin{lemma}\label{lem:mincomp}
Let $d$ pairwise disjoint vertices or edges of $G$ be prescribed,
where the sole prescription must be an edge if $d=1$. Suppose that
a cycle through all the prescriptions exists but none contains $q$
as well. Among the cycles through the prescriptions choose $Z$ so as
to minimize the order of the component $D$ of $G-V(Z)$ containing
$q$. Then
\[
       |\partial_G D|+
       |\{v\in\partial_G D : v\text{ is a prescribed vertex}\}|\le d.
\]
\end{lemma}
\begin{proof}
Call the $d$ closed arcs between successive prescriptions the
\emph{gaps}, and the vertices of $\partial_G D$ the \emph{contacts}.
Each prescribed vertex is in two gaps. If one gap contains two
contacts, join two consecutive ones in that gap by a path with
interior in $D$. Replacing the intervening arc by this path either
inserts $q$ or reduces the order of its component, since no vertex
in the discarded open arc has a neighbour in $D$. Thus each gap
contains at most one contact.
\end{proof}

We need the following special case of the three-vertex problem
of Watkins and Mesner~\cite{WM}.

\begin{lemma}\label{lem:three-terminal}
Let $x,y,z$ be distinct vertices of a connected graph $G$. Suppose
that for every $v\in V(G)$ all vertices in
$\{x,y,z\}\setminus\{v\}$ lie in the same component of $G-v$.
If no cycle contains all three, then there are three pairwise disjoint
connected vertex sets, each containing just one of $x,y,z$, with
exactly two neighbours outside it, neither among $x,y,z$.
\end{lemma}
\begin{proof}
The three vertices lie in one block, so any two lie on a cycle.
Apply Lemma~\ref{lem:mincomp} to each vertex with the other
two prescribed. There are at least two contacts, hence exactly
two and neither prescribed. Choose such a connected set for each terminal,
minimal under inclusion. For brevity write $\partial X$ for
$\partial_G X$.
For two of them $X,Y$, put $X'=X\setminus(Y\cup\partial Y)$
and define $Y'$ symmetrically. Both retain their prescribed
vertices and the sum of their boundary sizes is at most four,
since $\partial X'\subseteq(\partial X\setminus Y)\cup
(X\cap\partial Y)$ and similarly for $Y'$. The components of $G[X']$ and $G[Y']$ containing the
corresponding terminals each have at least two neighbours outside.
Thus each has exactly two, neither a terminal. Minimality
therefore gives $X=X'$ and $Y=Y'$.
\end{proof}

For an omitted edge we use the generalized hopping lemma of
Li, Liu and Ning~\cite[Lemma~3.4]{LLN}. See also
Sanders~\cite[Lemmas~5 and~6]{Sanders}.
Let $M$ be a nonempty matching in $F$, and let $ab$ be an edge disjoint
from $M$. For a cycle $Z$ containing $M$ and avoiding $a,b$, we call the
components of $Z-M$ its \emph{gaps}. For $U\subseteq V(Z)$ take, in each gap meeting
$U$, the smallest interval containing the points of $U$ in that gap.
Denote the set of ends of these intervals by $\Fr(U)$ and the union
of their strict interiors by $\Int(U)$. A one-point interval contributes
one end.

Let $A_0$ consist of the vertices of $Z$ reachable from $a$ by
a path in $F-b$ meeting $Z$ only at its last vertex. Obtain
$A_{i+1}$ from $A_i$ by adding each vertex of $Z$ joined to a
distinct vertex of $\Int(A_i)$ by a path in $(F-\{a,b\})-M$
internally disjoint from $Z$. Define $B_j$ from $b$ in the same way,
and write $A_*=\bigcup_{i\ge0}A_i$ and $B_*=\bigcup_{j\ge0}B_j$.

\begin{lemma}\label{lem:jump}
Suppose that $F-\{a,b\}$ contains a cycle through $M$ and that
no cycle of $F$ contains $M\cup\{ab\}$. We can choose $Z$ so that
no gap contains distinct vertices $\alpha\in A_*$ and $\beta\in B_*$.
Consequently
\[
                  |\Fr(A_*)|+|\Fr(B_*)|\le2|M|.
\]
These conclusions hold for any prescribed $Z$ for which $a$ and
$b$ lie in different components of $(F-ab)-V(Z)$.
\end{lemma}
\begin{proof}
Use the prescribed $Z$ in the separated case. Otherwise minimize
the order of the component of $a$ in $F-(V(Z)\cup\{b\})$.
If one gap contains distinct $u\in A_0,v\in B_0$, take them
as close as possible. First-contact paths from $a,b$ to $u,v$
cannot be disjoint, since then we can replace the $u,v$-interval
by a path through $ab$. Thus we are outside the separated case.
Their union contains a $u,v$-path avoiding $a,b$ with interior
in the component of $a$. Replace the interval by this path.
The component shrinks, since the discarded open interval misses
$A_0$, a contradiction.

Apply~\cite[Lemma~3.4(i)]{LLN} in $F-\{a,b\}$ with matching $M$,
$M_1=W=\varnothing$ and forbidden family all components off $Z$
adjacent in $F$ to $a$ or $b$. The neighbours on $Z$ of each lie entirely
in $A_0$ or entirely in $B_0$. Any path through $M$ avoiding the
family from $u\in A_0$ to $v\in B_0$, not both in $A_0\cap B_0$,
would close through $ab$. Indeed, intersecting first-contact paths
would put both ends in the intersection. These are the three
hypotheses of that lemma. Its hopping sets are precisely ours, so the
assertion follows. Each gap contributes at most two frontier
points, counting a shared point twice.
\end{proof}

In $F-\bigl(\{b\}\cup\Fr(A_*)\bigr)$ every component containing $a$
or meeting $\Int(A_*)$ meets $Z$ only in $\Int(A_*)$. Indeed, the
frontier prevents exit along $Z$, and a path leaving $Z$ at an
interior point must first return to $Z$ in $A_*$ if it returns at
a different point. In particular, these components contain
no end of $M$. The analogous assertion holds for $b$.

The following two lemmas concern rotations of paths covering a
matching. Let $M$ be a perfect matching on an independent set $Z$ of
\emph{roots} in $H$. Suppose no cycle of $H+M$ contains $M$.
Cover $M$ by disjoint paths in $H+M$ with ends in $Z$,
minimizing first their number $t$ and then their total length.
Call such a family \emph{optimal}. Each path begins and ends with
matching edges. The paths between consecutive matching edges
are \emph{segments}. Vertices off the paths are \emph{unused}.

Fix an end $f$ of an optimal family and designate another end as
\emph{free}, on a different path if $t>1$. We may extend the free
end to an unused neighbour. We may also delete the free end if it
is a nonroot. In either case the new end is free. Finally, we may
rotate as in P\'osa~\cite{Posa}. Join the free end to a nonroot $p$
on a path and remove an edge $pq$ of that path. If $p$ lies on the
same path, cut towards the free end. Otherwise choose the edge so
that the detached part containing $q$ avoids $f$. In either case
$q$ becomes free. In a rotation between two paths both parts of the
path being cut contain matching edges, since that path has both
ends in $Z$. Thus each path still contains an edge of $M$, and
for $t>1$ the free end remains off the path containing $f$.

\begin{lemma}\label{lem:trap}
Let $R^*$ be the set of attainable free ends. Put
\[
 A'=R^*\cap Z,\qquad B'=N_H(R^*)\setminus(Z\cup R^*),
 \qquad Y'=V(H)\setminus(Z\cup R^*\cup B').
\]
Then $|B'|\le |A'|-1$, and $f$ has no neighbour in $R^*$.
Every point of $B'$ has a neighbour in $R^*$ on an original path.
Every initially unused component adjacent to $f$ lies in $Y'$.
\end{lemma}
\begin{proof}
Joining a free end to $f$ would close a cycle through $M$ or give
a cover by $t-1$ paths. The same argument applies at the first
contact of a free end with an initially unused component adjacent
to $f$, since we may extend through the component to $f$. This
excludes the component from both $R^*$ and $B'$. If $|M|\ge2$,
neither $f$ nor its mate can become free. They remain on the path
of $f$, which for $t=1$ must contain all of $M$.

Whenever a neighbour of $p\in B'$ is free, extension forces $p$
to be used and rotation gives it a path neighbour in $R^*$.
In fact $p$ is always used, since insertion or deletion would
make it free. Only rotations at $p$ change its path neighbours,
exchanging one member of $R^*$ for another. Thus it has such a
neighbour on an original path.

Remove $M$ from the original paths. Every maximal
interval in $R^*$ contains a root. Otherwise its internal and
both bounding edges persist until a vertex of the interval first
becomes free, since every removed edge meets
the old or new free end. One side then remains intact, so trimming reaches
outside $R^*$, a contradiction. Thus each interval contains an
end of its component and accounts for at most one neighbour in
$B'$. The original free root is isolated, giving $|B'|\le|A'|-1$.
\end{proof}

We shall split a vertex into two roots with identical neighbourhoods
and match them. Their original vertex is their \emph{position}.
When compressing a prescribed path to a matching edge, we keep
a separate position for each end.

\begin{lemma}\label{lem:slots}
Orient an optimal family. Let $p$ be a used nonroot at distance
$j$ from the preceding root $r$. If a path of length $i+1$
joins an initial end $x$ to $p$ with unused interior, then
$j\le i+1$. At equality some optimal family has $r$ and all
original final roots as ends.
\end{lemma}
\begin{proof}
Extend from $x$ along the given path up to its last edge. Rotate
at $p$, cutting the edge to its predecessor in the original
orientation, and trim back to $r$. This replaces $j$ edges by $i+1$
and preserves the matching and the number of paths. Optimality
gives the inequality. At equality the new family is optimal and
retains all old final roots as ends. If $p$ was on a different
path, its suffix has joined the path of $x$ and its prefix now
ends at $r$. In particular, a final root originally on a different
path from $x$ is now on a different path from $r$.
\end{proof}

We call $j$ the \emph{number} of $p$ on its segment, supplied by the
preceding root or its position. Each matching edge supplies
at most one segment and the final edge none.

For the remaining lemmas we need some notation for set systems.
A family $\mathcal H$ of sets, called \emph{objects}, on a point set
$V$ is \emph{linear} if any two objects meet in at most one point.
A Berge cycle of length $g\ge2$ consists of distinct points
$x_1,\ldots,x_g$ and distinct objects $B_1,\ldots,B_g$ with
$\{x_i,x_{i+1}\}\subseteq B_i$ for each $i$, where $x_{g+1}=x_1$.
The minimum length is the \emph{Berge girth}, taken to be
infinite if there is no Berge cycle. This is half the girth of the
bipartite incidence graph on $V$ and $\mathcal H$.

Let $Q$ be the graph obtained by making each object a clique.
Give $B$ an integer weight $1\le k_B\le |B|-1$. Write $\rho$ for
the total weight, $\rho[D]$ for the weight of the objects contained
in $D$, and $\rho(D)$ for the weight of those meeting $D$.
In particular, $\rho(\{v\})$ is the weight incident with $v$.
We use the following form of tree replacement.

\begin{lemma}\label{lem:tree-block}
Suppose that $\mathcal H$ is linear and has Berge girth at least
$g\ge3$. Replace each object meeting $D\subseteq V$ by a tree on
its points and discard the other objects. The resulting graph $J$
has girth at least $g$ and
\[
       e(J)=\rho(D)+\sum_{B\cap D\ne\varnothing}(|B|-1-k_B).
\]
Let $a$ be a positive integer. If $\rho(X)\ge a|X|+1$ for all
nonempty $X\subseteq D$, we may choose the trees so that $D$ is
a vertex cover of $J$, the components of $J[D]$ and $Q[D]$ have
the same vertex sets, and $d_J(v)\ge a+1$ for all $v\in D$.
\end{lemma}
\begin{proof}
Give each point degree one in each incident object $E$.
The Pr\"ufer code lets us distribute $|E|-2$ further units
arbitrarily among the points of $E\cap D$. Thus outside
points are leaves in each tree, preserving connectivity on $D$.

For any set $X\subseteq D$ of points still below degree
$a+1$, let $c$ count the components of the incidence graph
on $X$ and the objects meeting it. The initial degree sum
on $X$ plus the available units is at least
\[
 \rho(X)+\sum_{E\cap X\ne\varnothing}(|E\cap X|-1)
 \ge (a|X|+c)+(|X|-c)=(a+1)|X|.
\]
Indeed, $|E|-1$ bounds the weight of $E$ from above.
For the two bounds we apply the hypothesis to each component
and count the edges of a spanning forest. Hall's theorem
therefore supplies all missing units. Distribute the rest arbitrarily.

Linearity gives the edge count. Replacing each maximal stretch
of a cycle in one tree by a passage through its object gives
a closed incidence walk without immediate reversal, proving
the girth bound.
\end{proof}

By the Moore bound of Alon, Hoory and
Linial~\cite{AHL}, a graph of average degree at least $d\ge2$ and
girth at least $g$ has at least
\[
 M_g(d)=2\sum_{i=0}^{\lfloor g/2\rfloor-1}(d-1)^i
             +(g\bmod 2)(d-1)^{\lfloor g/2\rfloor}
\]
vertices. Vertices of degree at most one may first be deleted without
decreasing the average degree.
We shall often compare $P_g(A-B/u)$ with $u$, where
$P_g(z)=M_g(1+z)$, $g\ge5$, $A\ge2$ and $B>0$. To prove
$P_g(A-B/u)>u$ on an interval with $z=A-B/u>0$, it suffices
to check its endpoints. We call this the \emph{endpoint test}. Indeed the equivalent inequality is $(A-z)P_g(z)>B$.
In the derivative of the left side all coefficients except the
leading one are nonnegative and the constant term is positive.
Thus the left side first increases and then decreases.

We record two estimates for graphs having a small vertex cover. Let
$D$ be a cover of order $x$ in a graph $G$ with $m$ edges and at
most $L$ vertices outside $D$. Suppose $G[D]$ has $p$ components.
Delete vertices outside $D$ of degree at most one. If $w$ vertices
and $w+t$ edges remain, then $t\ge m-x-L$ and
$w+t\ge x-p+2(w-x)$. Hence $w\le\min\{x+L,x+t+p\}$.
For $p=1$ and $m=3x+1+h$ we have
\begin{equation}\label{eq:prune}
\begin{aligned}
 w&\le\min\{x+L,x+t+1\},\\
 t&\ge\max\left\{2x+1+h-L,\frac{2w-L-1+h}{3},2w-3L+1+h\right\}.
\end{aligned}
\end{equation}
The last two bounds follow by substituting $x\ge w-t-1$ and
$x\ge w-L$ in the first. At girth at least $g$ and for $t\ge0$
we have $P_g(1+2t/w)\le w$. When the lower bound for $t$ is the
maximum of a positive constant and lines $aw-b$ with $a\ge1/2$
and $b>0$, we can therefore use the endpoint test on each linear
part and monotonicity on the constant part.

If the girth is at least five, $D$ spans $b$ edges and there are
$s$ vertices outside $D$, counting pairs in $D$ at distance one
or two gives
\begin{equation}\label{eq:pairs}
 \binom{x}{2}\ge b+\max\{0,2b-x\}
                 +\max\{m-b-s,2(m-b)-3s\}.
\end{equation}
Indeed the sums of the numbers of neighbours in $D$ over vertices
inside and outside $D$ are $2b$ and $m-b$, respectively. Use
$\binom{r}{2}\ge\max\{0,r-1,2r-3\}$ at each centre. In particular,
for $3\le x\le6$ and $s\le6$ we have $m\le3x$, strictly if $G[D]$
is connected. For $b\ge x-1$ and $m\ge3x$ the right side is at least
$4x-8$. For $b\le x-2$ and $m\ge3x+1$ it is at least
$\max\{3x-5,5x-14\}$. Both exceed $\binom{x}{2}$ in this range.

For the small orders needed below we record the following extremal
numbers. The first set of values is due to Garnick, Kwong and
Lazebnik~\cite[Theorem~3.1]{GKL}. For the second see Yang, Lin,
Dong and Zhao~\cite{YLDZ} and the tables of Afzaly and
McKay~\cite{AM}, which also give the multiplicities.

\begin{lemma}\label{lem:fiveorders}
For graphs of girth at least five, the maximum numbers of edges on
$11,12,13$ vertices are $16,18,21$, respectively. On $14\le n\le23$
vertices the maximum is at most $3n-19$, with values $28,31,34,50$
for $n=16,17,18,23$, respectively. At order $24$ the maximum is $54$.

If a linear weighted system of Berge girth at least five has
$n\ge14$ points and $\rho\ge3n-18$, then $n\ge24$. At equality
every object $B$ has size at most three and weight $|B|-1$.
\end{lemma}
\begin{proof}
For the last assertion apply Lemma~\ref{lem:tree-block} with $D=V$.
At $n=24$ every tree replacement has exactly $54$ edges, so
$k_B=|B|-1$ for each $B$. Deleting a vertex gives minimum degree
at least $54-50=4$. Counting vertices within distance two of a
vertex of maximum degree gives $1+\delta\Delta\le24$. Thus all
degrees are four or five. Moving the centre of a star on $B$
increases the degree of the new centre by $|B|-2$, so $|B|\le3$.
\end{proof}

\begin{lemma}\label{lem:plane}
For graphs of girth at least six, the maximum numbers of edges on
$16,17,18,20$ vertices are $24,26,29,34$, respectively. For
$21\le n\le32$ there are at most $3n-27$ edges, except at $n=26$,
where a unique graph attains the maximum of $52$.
\end{lemma}

Let $U_g(j)$ be the minimum of the applicable upper bounds above
and the following Moore bounds for $j\ge2$,
\[
     \left\lfloor j\sqrt{j-1}/2\right\rfloor\quad(g=5),\qquad
     \left\lfloor j(1+\sqrt{2j-3})/4\right\rfloor\quad(g=6).
\]
Set $U_g(0)=U_g(1)=0$. For $g\ge7$ let $U_g(j)$ be the maximum
number of edges in a graph of order $j$ and girth at least $g$.

\begin{lemma}\label{lem:full}
Let $\mathcal H$ be a linear weighted system on $n$ points of
Berge girth $g\ge5$. Assume that no two-point object belongs to
a Berge $g$-cycle. Fix a Berge $g$-cycle whose objects have union
$S$, and put $\lambda=\sum_B(|B|-1-k_B)$, summed over its objects.
Then
\[
                    \rho\le n-\lambda+U_g(n-|S|).
\]
\end{lemma}
\begin{proof}
Call the objects of the cycle displayed. They have total weight
$|S|-\lambda$ since consecutive ones meet in just one point and
nonconsecutive ones are disjoint. Every other object meets $S$ in
at most one point, since two points would close a Berge cycle of
length at most $\lfloor g/2\rfloor+2<g$.

Assign each point of $S$ to a displayed object containing it.
If two such points have a common neighbour outside $S$, their
assigned objects have cyclic distance $d$ satisfying
\[
            g-2\le d+1\le\lfloor g/2\rfloor+1.
\]
Indeed the two further objects and at most $d+1$ displayed
ones give a cycle. Hence $g=5$ or $6$, both inequalities are
equalities and both further objects have size at least three.
An outside point therefore sees at most
$\lfloor g/(g-3)\rfloor=2$ points of $S$ in these cases.

Replace each nondisplayed object by a star centred outside $S$.
Each object meeting $S$ loses one edge on deleting $S$. Charge this
edge equally to the outside points of the object. By the preceding
paragraph each outside point receives at most one unit. Since the
remaining graph has girth at least $g$, the nondisplayed objects
have weight at most $n-|S|+U_g(n-|S|)$.
\end{proof}

The next lemma bounds the boundary of
a small connected set without an assumption on the order of the graph.

\begin{lemma}\label{lem:sides6}
Let $J$ have girth at least six. Suppose $D$ is a connected
set of $d\le11$ vertices with
at most ten neighbours outside and at least $3d+1$ incident
edges. Then $d\le4$.
\end{lemma}
\begin{proof}
Take a spanning tree $T$ on $D$. Call two vertices of $D$ partners
if a two-edge path outside or partly outside $T$ joins them.
Such paths have distinct end pairs at tree distance at least
four. Each vertex's partners are independent, since an edge
between them gives an odd closed walk of length five.
Each edge of $J[D]$ outside $T$ gives two pairs by extending
it at either end towards the other along $T$. An outside
vertex with $k$ neighbours in $D$ gives $\binom k2\ge
\max\{k-1,2k-3\}$. Thus the $2d+2$ or more incident edges
outside $T$ give at least $\max\{2d-8,4d-26\}$ pairs.

We show by induction that the distance and independence
conditions in $T$ give at most $F(d)=1+(d-4)^2/3$ pairs. This suffices
by convexity on $[5,9]$ and $[9,11]$. Assume the diameter
is at least four. Delete the neighbour $x$ of a longest path
end together with its $j$ leaf neighbours. The remaining
$m=d-j-1\in[3,9]$ vertices give at most $(m-3)^2/4$ pairs
by induction and integrality, since there are none for $m\le4$
and $F(m)-(m-3)^2/4=(m-7)^2/12$.

Only the at most $m-2$ vertices at distance at least three
from $x$ can partner deleted vertices, each at most $j$.
If there are $m-2$ and they are independent, all are leaves
at a common neighbour. Only opposite leaves can pair, giving
at most $j(m-2)\le(d-3)^2/4\le F(d)$ pairs.
Otherwise at most $m-3$ qualify or two adjacent ones together
have at most $j+1$ deleted partners. Thus the total is at most
\[
 (m-3)^2/4+j(m-3)+1=F(d)-(d-4-3j)^2/12.\qedhere
\]
\end{proof}

The following count to distance three will be used for the two
smallest girths at which we rotate paths. Write $u_+=\max\{0,u\}$.

\begin{lemma}\label{lem:distance-three}
Let $J$ be a graph of girth at least seven with a vertex cover $D$
of order $x$. Write $S=V(J)\setminus D$ and $L=|S|$. Suppose that
$d_J(v)\ge4$ for all $v\in D$, and put $\epsilon_v=d_J(v)-4$ and
$E=\sum_{v\in D}\epsilon_v$. For $v\in D$ let $q_v$ count vertices
at distance greater than three from $v$, including vertices in
other components. Then
\begin{equation}\label{eq:distance-three}
 x^2-(41-L)x+12L\ge11E+\sum_{v\in D}q_v .
\end{equation}
If $J$ has girth at least eight and $m=e(J)\ge3x+1$, then every
$v\in D$ of degree four satisfies $3q_v\ge\min\{18,2x+2-L\}$.
\end{lemma}
\begin{proof}
Write $a_v=d_{J[D]}(v)$, $k_z=d_J(z)$ for $z\in S$, and put
\[
 r_v=\sum_{z\in S\cap N_J(v)}(k_z-1),\qquad
 b_v=a_v+\sum_{z\in S\cap N_J(v)}(1-1/k_z).
\]
The branches at $v$ are disjoint through distance three.
A branch through $u\in D$ contributes at least $3a_u+r_u$ vertices
at distances two and three. Indeed there are $d_J(u)-1$ choices
for the second step, and the $a_u-1$ choices in $D$ each give
at least three third steps. The remaining choices give $r_u$ third
steps in total. A branch through $z\in S$ contributes at
least $4(k_z-1)$. Summing over $v$ gives
\[
 x(x+L-5)-\sum_{v\in D}q_v\ge
 \sum_{v\in D}\bigl(3a_v^2+(4+a_v)r_v+\epsilon_v\bigr).
\]
Each summand is at least $12b_v-12-\epsilon_v$.
Indeed, writing $a=a_v$, we have
$12(1-1/k_z)-(4+a)(k_z-1)\le(2-a)_+$, and
$(4+\epsilon_v-a)(2-a)_+\le3(a-2)^2+2\epsilon_v$.
Summing the definitions of $b_v$, each nonisolated $z\in S$
costs just one, so $\sum b_v\ge4x+E-L$, proving \eqref{eq:distance-three}.

If $J$ has girth at least eight and $d_J(v)=4$, then
$3q_v\ge\min\{18,2x+2-L\}$. To see this, suppose $q_v\le5$.
The ball of radius three about $v$ induces a tree.
Each vertex outside the ball sees at most one vertex in each of the
four branches. Two adjacent outside vertices see disjoint sets of
branches, saving at least four edges in this count. The graph outside
the ball is a forest with at most four edges. Thus
$3x+1\le m\le x+L-1+3q_v$, as required.
\end{proof}

\section{Proof of Theorem~\ref{thm:ces}}\label{sec:proof}

Suppose that Theorem~\ref{thm:ces} fails. Choose a counterexample $G$ of
minimum order $n$ and, subject to this, of minimum size. By
Lemma~\ref{lem:six}, $n\ge7$. We first obtain some restrictions
on the small cuts of $G$.

We call adjacent degree-four vertices with three common neighbours
a \emph{pair}, and these neighbours its \emph{attachments}.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Claims 1\textendash 2. Small cuts and triangles}{groupcritical}
\begin{claim}\label{cl:critical}
We have $n\ge9$, $e(G)=3n-7$, $\delta(G)\ge4$ and $G$ is
$3$-connected. Every three-cut is independent and leaves two
components. If a member of such a cut has just two neighbours in one
component and they are adjacent, they form that component.
\end{claim}
\begin{claimproof}
An extra edge or a vertex of degree at most three would leave
an extremal graph on deletion, contradicting Lemma~\ref{lem:six}
or making $G$ $3$-degenerate, contrary to Corollary~\ref{cor:degen}.
For $n\le8$ a Hamilton cycle by Dirac's theorem~\cite{Dirac}
leaves at least $n$ chords, hence a cycle.

A separation of order at most one has sides of order at least six
($K_5$ is excluded), giving at most $3(n+1)-14$ edges.
Thus $G$ is $2$-connected. In a proper induced extremal subgraph
a degree-three vertex would start an exterior path of length
at least two, violating Lemma~\ref{lem:six}. Hence
\begin{align}
 e(G[W])&\le3|W|-8 &&(W\subsetneq V(G),\ |W|\ge6),\label{eq:proper}\\
 \inc_G(D)&\ge3|D|+1 &&(1\le|D|\le n-6).\label{eq:tri-loss}
\end{align}

Sides of two- or three-cuts have order at least five. At five,
interior vertices are universal there, so three would meet just
nine edges, violating \eqref{eq:tri-loss}. Summing \eqref{eq:proper}
thus excludes two-cuts. A five-vertex side has a pair $u,v$
attached to $S=\{a,b,c\}$. An edge $ab$ and a path $bPa$ through
another component give $aucvbPa/abuv$, so \eqref{eq:proper}
extends to this side. For every three-cut $S$,
\[
 3n-7+e(G[S])\le3(n+3)-16=3n-7.
\]
Thus $S$ is independent and each component $X$ meets $3|X|+1$
edges, giving two components. For $t\in S$, \eqref{eq:proper}
on $(X\cup S)-t$ gives $d_X(t)\ge3$ if $|X|\ge4$.
In a three-vertex path both ends see $S$. A triangle $uvw$
sends seven edges to $S$, say to $ab,ac,abc$ respectively,
giving $aubwcv/uvw$. Coincident smaller sets $ab$ would make
$\{a,b,w\}$ a nonindependent three-cut.
\end{claimproof}

\Needspace{5\baselineskip}
\begin{claim}\label{cl:pairs}
Every triangle contains a pair. Deleting a pair preserves
$3$-connectivity. Distinct pairs are disjoint and share at
most one attachment.
\end{claim}
\begin{claimproof}
For a pair $u,v$ attached at $a$, \eqref{eq:tri-loss} gives
$d(a)+5=\inc_G(\{u,v,a\})\ge10$. Thus pairs are disjoint and
deleting one leaves minimum degree at least three.

Delete a pair or the edges of a triangle containing no pair.
Mark the attachments or triangle vertices respectively.
After any cut of order at most two each component contains a mark
by $3$-connectivity, so one contains just one mark $t$.
Unless isolated, $t$ completes a three-cut of $G$. By independence
its only neighbours opposite are the deleted pair or the other
two triangle vertices. By Claim~\ref{cl:critical} these form the
whole opposite component, impossible since another mark survives
in the first case and the triangle contains no pair in the second.

Thus only degree-two marks can be isolated, settling connectivity.
In the triangle case at most two have degree two by
\eqref{eq:tri-loss}, with distinct neighbourhoods since otherwise
they form a pair. Suppress them. Lemma~\ref{lem:three-edges}
gives a cycle through the three representatives enclosing
the triangle on expansion.

Finally, for pairs $u,v$ and $r,s$ with attachments $abc$ and
$abd$,
use $auvbrcs/avcubsr$ if $c=d$, and $uardsbvc/avubrs$ otherwise.
\end{claimproof}

Remove all pairs, leaving $V_0$. The surviving \emph{ordinary}
edges and attachment triples are objects meeting pairwise in
at most one point. For $W\subseteq V_0$ let $f(W)$ count objects
contained in $W$ and $L_W$ be their union as cliques, triples
giving \emph{prescribed} triangles. Restoring each pair replaces one triple
by seven edges, so $f(V_0)=3|V_0|-7$.

Let a cycle $C$ in $L_W$ use distinct objects, with distinct
third points off $C$ for its triples. Delete these objects,
restoring one edge per deleted triple. No cycle through $V(C)$
uses all restored edges. Indeed, at a triple $abc$ with pair
$u,v$, lift inner edge $ab$ and outer passage $ac$ to $aub,avuc$.
For outer passage $ab$ use $auvb,avcub$, interchanging them
if $c$ already occurs on the outer cycle. An undeleted triple supplies at
most two outer edges (otherwise its triangle equals $C$).
Route them through different pair members, giving nested cycles in $G$.

Restoring a shortest Berge cycle thus shows the triples have
acyclic incidence graph. Hence $9\le n\le2|V_0|-1$.
Choose $U_0\subseteq V_0$ of minimum order $h\ge5$ with
$f(U_0)\ge3h-8$, and put $F=L_{U_0}$.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Claims 3\textendash 5. The support graph}{groupordinary}
\begin{claim}\label{cl:ordinary}
We have $h\ge9$, each point belongs to at least four objects in
$U_0$, and $F$ is $4$-connected. Every triangle is prescribed
and every square ordinary.
\end{claim}
\begin{claimproof}
A nonprescribed triangle $abc$ uses one or two triples by
Claim~\ref{cl:pairs} and acyclicity. Say $ac$ is ordinary and
$abp$ has pair $u,v$. Put $H=G-\{u,v\}$, which is $3$-connected.
For ordinary $bc$, $d_H(c)\ge4$ and $H-c$ is $2$-connected,
giving a two-fan from $c$ to $a,b$ avoiding $ca,cb$.
For a triple $bcq$ its pair attaches only at $q$ in the connected
graph $H-\{b,c\}$. Thus $d_H(c)\ge5$ gives a $c,a$-path avoiding
$ca,b$ and this pair. Close by $ab$ or $ab,bc$ respectively and lift.

Keeping two edges per triple gives a triangle-free graph, so
$3h-8\le h^2/4$ by Mantel's theorem. Hence $h\ge8$, with
equality requiring an ordinary $K_{4,4}$, whose cyclic differences
$0,1$ and $2,3$ yield edge-disjoint Hamilton cycles.
Minimality gives the incidence bound and excludes separations
of order at most three, whose sides have order at least five
and give $f(U_0)\le3(h+3)-18$.

Suppose a square $abcd$ uses a triple. By the triangle assertion
its objects are distinct with distinct third points off the square.
Removing them gives $K$ with independent terminals $a,b,c,d$
retaining at least two objects, others at least three.
For $|R|\le2$, any component of $K-R$ of order at most
$4-|R|$ is a singleton terminal. Indeed a nonterminal would
see all three others on its side
by ordinary edges, forming a triangle with an interior neighbour.
Two sides of order at least five give
$3h-8\le f(U_0)\le3(h+|R|)-18+4$.
Thus $K$ is $2$-connected, and each two-cut either isolates a
terminal or forces equality with all removed objects crossing
between interiors.

At most three triples occur by acyclicity. For three on $ab,bc,cd$
join $a,d$ in $K-\{b,c\}$, since neither is isolated and the
middle object cannot cross. For two on $ab,cd$ take two disjoint
$\{a,b\},\{c,d\}$-paths in $K$. Restoring the indicated edges
closes a cycle enclosing the square on lifting.

For $abp,bcq$ seek an $a,c$-path through $d$ in $K-b$.
Otherwise some $z$ blocks $d$ from $\{a,c\}$ there.
No terminal sees $b$ in $K$, so no singleton occurs on deleting
$b,z$. Separating any component other than $X$ containing $d$
forces $cd,da$ to cross. Thus there is just one other component
$Y$, containing $a,c$, and $p,q\in X$.
Since $b$ sees $X$ but misses $d,p,q$, $W=X\cup\{b,z\}$
has order at least six. Equality $f(W)=3|W|-9$ forces at least
three objects per point by minimality, so $d_K(d)\ge3$.
In $K-z$ take a two-fan from $d$ to $b,q$.
A blocker would lie in $X$ and also separate $d$ from $c$
since $b$ sees $Y$. Then $bcq$ cannot cross and $d$ cannot
be isolated. Join $a,c$ in $Y$ and close through the fan
by restoring $ab,cq$.

For $abp$ alone any two-cut of $K+ab$ isolates $c$ or $d$,
since crossing of $bc,cd,da$ separates $a,b$. Isolating both
$c,d$ or detaching $a,b$ together would give a nonprescribed
triangle via a common neighbour. Suppress degree-two terminals
and prescribe their representatives for $c,d$ together with
$ab$ in Lemma~\ref{lem:three-edges}. The suppression edges are new
and independent of each other and $ab$ by triangle exclusion.
With three edges, deleting them leaves $K-\{c,d\}$ connected
since $cd$ cannot cross and no terminal sees $c,d$. Again lift
to enclose the square.
\end{claimproof}

Henceforth in $F$ inner cycles are ordinary unless indicated.
Outer passages through prescribed triangles lift via distinct
pair members.

\Needspace{5\baselineskip}
\begin{claim}\label{cl:k34}
Every $K_{3,3}$ in $F$ extends to a $K_{3,4}$. In any $K_{3,4}$
the smaller part has degree four throughout and each outsider
sees at most one vertex of the larger part.
\end{claim}
\begin{claimproof}
Delete the edges of a $K_{3,3}$ with independent parts
$A=\{a,b,c\},B=\{1,2,3\}$. Disjoint paths $aP1,bQ2$ give
$aP1c2Qb3/a1b2$. Thus some $v$ separates the parts by Menger.
Each vertex of the copy reaches the opposite part through an outside neighbour
since $F-A,F-B$ are connected, so $v\notin A\cup B$.

Let $X,Y$ be the unions of components of $F-(A\cup B\cup\{v\})$
seeing $A,B$ respectively. For $|X|\ge2$ pair $A\cup\{v\}$
by disjoint paths through $X$. Indeed duplicate two vertices of
$X$, preserving $4$-connectivity, link the four copies disjointly
to $A\cup\{v\}$ and identify duplicates. If also $|Y|\ge2$,
the pairings join $a,b$, $1,2$ and $c,3$ (via $v$) up to
relabelling. Close by $a1,b3,c2$ to enclose the complementary
six-cycle.

Say $|X|\le1$. If empty, all of $A$ sees $v$. A sole vertex of $X$
sees $A\cup\{v\}$, so $A$ misses $v$ by triangle exclusion.
Thus $A$ has four common neighbours and no others. In a $K_{3,4}$
the smaller part has this property, else every opposite triple
does, giving a $K_{4,4}$.

If an outsider $x$ sees $1,2$ in the larger part $\{1,2,3,4\}$,
a four-fan to it avoids $A$. Close the arms ending at $3,4$
by $3a1b2c4$ to enclose $x1c3b4a2$.
\end{claimproof}

\Needspace{5\baselineskip}
\begin{claim}\label{cl:small}
Let $W\subseteq U_0$ have order $w=8$ or $9$. At nine assume
any two vertices of degree below four in $L_W$ are joined in
$F$ by an exterior path of length at least two.
Then $f(W)\le2w-3$.
\end{claim}
\begin{claimproof}
Contracting a prescribed triangle and keeping one edge per
remaining triple gives a simple triangle-free graph by
Claim~\ref{cl:ordinary}, so $f(W)\le1+(w-2)^2/4$.
Thus assume $L_W$ ordinary with $e\ge2w-2$ edges.
A $K_{3,3}$ extends to a $K_{3,4}$ meeting $W$ in $j\ge6$
vertices. The remainder induces a forest, each vertex seeing
at most one of these $j$ by Claim~\ref{cl:k34}, giving
$e\le3(j-3)+2(w-j)-1<2w-2$.

If bipartite, parts $3,w-3$ or $4,4$ miss at most two edges,
forcing $K_{3,3}$. Only sizes $4,5$ remain. Every three rows
of the incidence matrix have zeros in at least three columns,
so the at most four missing edges form a matching of four,
say $0x,1y,2z,3t$, with fifth column $f$. Close $x1z3f2t0y$
by an exterior path to enclose $x2y3$.

Otherwise take the disjoint independent neighbourhoods $A,B$
of ends of an edge maximizing degree sum. Since
$(d-3)(d-4)\ge0$ for integral $d$,
\[
 (w-1)e\ge(|A|+|B|)e\ge\sum_{v\in W}d_{L_W}(v)^2
 \ge14e-12w>7e.
\]
Hence $w=9$, $|A|+|B|=8$. The remaining vertex sees nonempty
sets $S\subseteq A,T\subseteq B$ of sizes $s,t$, with no
edges between them. Thus
\[
 16\le e\le |A||B|+1-(s-1)(t-1).
\]
For sizes $3,5$ equality holds. Avoiding $K_{3,3}$ forces
$t\ge3$, hence $s=1$, giving $T$ three common neighbours.
For $4,4$ neither $s$ nor $t$ is one, else three rows or
columns miss at most one edge. Thus $s=t=2$ with equality,
giving a pentagon blown up to classes $aa',bb',cc',dd',e$.
Close $abcdea'b'c'd'$ by an exterior path to enclose $cd'eab'$.
Both exterior paths join degree-three vertices of $L_W$.
\end{claimproof}

Choose $U\subseteq U_0$ of minimum order $u\ge9$ with
$f(U)\ge3u-11$ and each point in at least four objects in $U$,
possible by Claim~\ref{cl:ordinary}. Write $G=L_U$.
No degree-four vertex lies on a prescribed triangle.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Claims 6\textendash 7. Four-cycles and twins}{groupcore}
\begin{claim}\label{cl:core}
We have $u\ge13$, and $u\ge14$ if $G$ contains a $K_{3,4}$.
Every connected $D$ of order $1\le d\le u-9$ satisfies
$\inc_G(D)\ge3d+1$. The graph $G$ is $4$-connected.
Every four-cut is independent and leaves one component of
order at least five and either at most three singletons or
one claw. Every square meeting the claw uses two leaves.
\end{claim}
\begin{claimproof}
Suppose $W\subsetneq U$ has order $w\ge8$ and every point
in fewer than four objects in $W$ sees a fixed component of
$G-W$. Then
\[
 f(W)\le3w-12+\mathbf1_{\{w=8\}}.
\]
Claim~\ref{cl:small} starts induction at eight and nine.
In a larger violation minimality supplies such a deficient point.
Deleting it costs at most three objects and enlarges the component,
which now sees all newly deficient points. Taking $W=U\setminus D$
proves the deletion bound with an extra $t=f(U)-3u+11$.

Sides of a minimum cut satisfy this condition since every component
sees the cut. Adjacent interior vertices force order at least
eight by disjoint neighbourhoods, or at least nine across a
prescribed edge by degrees at least five and one common neighbour.
Thus cuts of order at most three give $f(U)\le3(u+3)-22$,
and four-cuts with two components of order at least five give
$f(U)\le3(u+4)-24$, both impossible.

A prescribed triangle has at least nine distinct outside neighbours,
each seeing at least three beyond these nine by Claim~\ref{cl:ordinary},
so $u\ge15$. At thirteen a $K_{3,4}$ allows only $12+6+9<28$
edges by Claim~\ref{cl:k34} and Mantel's theorem.

Claim~\ref{cl:small} excludes nine. For $10\le u\le12$,
$u(4+t)\le2(3u-11+t)$ by singleton deletion, forcing $t=0$
and $u=11,12$. A $2$-connected $4$-regular graph of order
at most twelve has nested cycles even after subdividing one
edge. A Hamilton cycle by Jackson's theorem~\cite{Jackson}
encloses a complementary cycle avoiding that edge, unless
the complementary factor is Hamiltonian through it, when we
interchange cycles. This settles eleven. At twelve, for adjacent
degree-five vertices delete their edge. For two sharing $z$,
delete their edges to $z$ and suppress $z$. Both yield simple
$2$-connected $4$-regular graphs by triangle exclusion and
$4$-connectivity.

Otherwise a degree-six neighbourhood, or one degree-five vertex
with the other's neighbourhood, gives six independent vertices
meeting at least $24$ of $25$ edges. The balanced bipartite
crossing graph has minimum degrees at least four and three.
Adding a missing edge cannot create a first Hamilton cycle,
since one of six disjoint successive pairs on the old spanning
path joins both ends in reverse order. Thus a Hamilton cycle
exists and leaves a cycle of chords.

For a four-cut $S$, a component $D$ of order two to four
has four degree-four vertices by the neighbourhood count.
Since $13\le\inc_G(D)=16-e(G[D])$, it is a tree.
A leaf sees three cut vertices missed by its neighbour, forcing
a claw whose leaves see the same triple and centre the fourth.
Claim~\ref{cl:k34} on the leaves and their neighbours gives
independence of $S$, excludes further small components and
forces squares meeting the claw to use two leaves.
Otherwise singletons have independent neighbourhood $S$ and
four give $K_{4,4}$. Now use $u\ge13$.
\end{claimproof}

Call degree-four vertices with the same neighbourhood \emph{twins}.

\Needspace{5\baselineskip}
\begin{claim}\label{cl:square}
Every square of $G$ has opposite twins.
\end{claim}
\begin{claimproof}
Suppose a square $Q$ has none. Put $H=G-E(Q)$ with terminals $T=V(Q)$.
After cutting at most two vertices every component meets $T$.
If disconnected, a component with one terminal is a singleton
by $4$-connectivity, requiring a two-cut. Two such singletons
give opposite twins.

Consider a cut $S$ of order at most two splitting $T$ two against
two, with $X$ a smaller component, or a cut $S$ of three nonterminals
separating a terminal $t$ from the others, with $X$ its component.
Put $I=X\cap T$. Unless $X=I$, $S\cup I$ is an independent
four-cut of $G$ by Claim~\ref{cl:core}. Its large component lies
opposite, by size in the split and since a claw containing the
other three terminals gives opposite twins otherwise.

Each member of $I$ needs two neighbours in $X\setminus I$,
and so sees all leaves in the claw case. If $|I|=2$, a claw or
three singletons give a $K_{3,4}$ whose larger part contains $I$.
Either opposite-side terminal sees both members of $I$, contrary
to Claim~\ref{cl:k34}. Two singletons give opposite twins.
For $I=\{t\}$ deleting $t$ with a claw costs $13+2=15$ edges,
contrary to Claim~\ref{cl:core} since the claw gives a $K_{3,4}$
and $u\ge14$. Thus $H$ is $2$-connected,
every two-cut isolates a terminal, and in the second case
$X$ consists of $t$ and possibly leaves seeing $S\cup\{t\}$.

Since $\inc_G(T)\ge13$, choose $x\in T$ with $d_H(x)\ge3$.
Suppress degree-two terminals in $H$. Lemma~\ref{lem:three-edges}
gives a cycle through $T\setminus\{x\}$ on expansion.
Indeed suppression edges are new and distinct by triangle
and twin exclusion. Three have no common end since consecutive
terminals share no neighbour, and deleting them leaves
$G-(T\setminus\{x\})$.

Inserting $x$ would enclose $Q$. Choose this cycle, the \emph{rim},
by Lemma~\ref{lem:mincomp} with $q=x$. Two contacts could
neither isolate $x$ nor leave just one terminal on the rim.
Hence there are three, one inside each gap.
Off the rim $x$ stands alone or has leaves seeing all contacts.
In the latter case $x$ misses the contacts by triangle exclusion,
so there are exactly three leaves since $K_{4,4}$ is excluded.

Delete $x$ and its leaves from $H$ to obtain $D$.
No path between contacts in $D$ covers all remaining terminals,
since it would close through $x$. For any remaining terminal $y$
read the rim as $p,u,r,v,q,y$ with contacts $p,r,q$.
Stop paths from $y$ on first reaching $[p,q]$ through $r$.
No two such paths disjoint except at $y$ end in
\[
 [p,u]\cup(r,v].
\]
Within either interval replace the intervening arc to get a
forbidden $p,q$-path. Across intervals follow $q,v,y,u,r$
via both paths. Likewise for $[u,r)\cup[v,q]$.

By Menger choose single blockers $s,t$ for these unions
respectively, as far from $y$ towards $p,q$ as possible on
the complementary arc. Then $s,t,r$ separate $y$ from $u,v$
even in $H$, since the deleted part attaches only on $[p,q]$.
Thus $y$ sees just $s,t$ and possibly $r$, or only leaves
seeing all three, with rim segment $siyjt$.

For $Q=xyvux$, $y$ misses the contacts by triangle exclusion
if $x$ sees them, by Claim~\ref{cl:k34} otherwise.
Leaves at $y$ give nested cycles, following arcs between
successive rim labels. If $x$ sees the contacts take
$xuriyvqtjsp/xrjy$, allowing $s=p,t=q$ and suppressing repetitions.
With leaves $l,m,n$ at $x$ use $xuvyitjsplqmrn/xlrjy$,
where $s\ne p,t\ne q$ by Claim~\ref{cl:k34}.
Thus both neighbours of $x$ on $Q$ see only their two internal
blockers in $H$.

Write $Q=xywzx$ and label the rim
\[
 0\,a\,y\,A\,1\,b\,z\,B\,2\,c\,w\,C\,0
\]
with contacts $0,1,2$ and open intervals $a,A,b,B,c,C$.
A link is a path in $D$ meeting the rim precisely in its
distinct ends and using no rim edge. Write $aB$ for a link
between those intervals, allowing rotations and reflections.

No link joins distinct intervals of like case, even including
their bounding terminals. An $ab$ link gives $0Cwc2BzbayA1$.
Thus links touching distinct lower-case or distinct upper-case
intervals are internally disjoint.
\begin{enumerate}
\item[(i)] Given $aC$, bypass $0$ along it. A link from $0$
to any other interval or terminal extends its arm into a gap
already containing a contact, allowing insertion of $x$.
\item[(ii)] Given $aB$, paths $1AyaBzb,1bzBayA$ reach any
point of $b,A$ respectively through $y,z$. Neither links to
$2cwC0$, or we extend through $w$ to a contact.
Thus at most one of $aB,bC,cA$ occurs.
\end{enumerate}

At $y$ maximality towards $0$ gives a path avoiding $0$
first reaching $B$ or $C$, else $0$ blocks the first union.
It last leaves the open $0,y,1$-arc from $a$, since $A$
is excluded. Likewise $A$ links to $b$ or $c$.
An $aA$ link must join the blockers to avoid bypassing either.
An edge gives a triangle through $y$. For a longer link its
component off the rim attaches only at the blockers and $2$
by the same blocking property, violating $4$-connectivity.
Repeat at $z$.

Now $aB$ confines $A,b$ to each other and $1$ by (ii),
giving the cut $\{1,y,z\}$. Thus $aC,cB$ occur, as does $bA$,
else both $bC,cA$ occur. By (i), $1$ cannot link to $w,c,C$.
Hence $w$ neither sees $1$ nor has leaves seeing it.
Its two blockers are internal since $c,C$ are nonempty.
As at $y$ this excludes $cC$. By (ii) one of
$\{C,a\},\{A,b\},\{B,c\}$ has no link to another group,
and by (i) none to other contacts. Its own contact and bounding
terminals give a three-cut, contradicting Claim~\ref{cl:core}.
\end{claimproof}

Write $F=L_U$. Group degree-four vertices by open neighbourhood.
Nonsingleton groups have size two or three since $K_{4,4}$ is
excluded. Their union is independent, as adjacent groups give
a square of degree-four vertices violating Claim~\ref{cl:core}.

Call the $h$ remaining vertices \emph{points}. On their set $V$
take ordinary edges and prescribed triangles (types $O,A$,
weight one), and each nonsingleton group's common neighbourhood
as objects. Each such four-point block has the group members
as \emph{copies}. Two copies give a double $B$ of weight two,
three a triple $T$ of weight three. Expansion restores the
copies and replaces prescribed triangles by the original pairs
joined to their three points. This subgraph of the original
counterexample has no nested pair.

By Claims~\ref{cl:core} and~\ref{cl:square} each point has
incident weight at least four. Restoring each copy gives four
edges for one unit, so $\rho[V]\ge3h-11$. The system is linear,
that is, objects meet pairwise in at most one point.
Indeed a four-point block is independent. Two members with
a common neighbour outside its copies form a square with that
neighbour and a copy, forcing them to be twins by
Claim~\ref{cl:square}, although all twins were removed.
The other objects already meet pairwise in at most one point.

We call a nonordinary object a \emph{block}, and a block
used by a Berge cycle a \emph{mark} of the cycle. If every
object of the cycle is a block, the cycle is \emph{fully marked}. A Berge triangle uses
at least two four-point objects, a quadrilateral at least one,
since otherwise $F$ has a nonprescribed triangle or a four-cycle
with at most one copy.

Consider a shortest Berge cycle.
We call its points \emph{corners} and its objects
\emph{displayed}. All other objects are called \emph{further objects}. The extra points, or \emph{spares}, of displayed objects are distinct and
off the corners. In $F$ remove the displayed edges, triangles
and copies, identifying the two extra points of each displayed
four-point object to one letter $p$, remembering the incidences.
For triples add free edges from $p$ to both corners. Call the
result $R$. We also call corners letters.

A \emph{partial cycle} uses $R$ together with one prescribed edge per
displayed nonordinary object, visiting every corner and using
all prescriptions. At corners $x,y$ prescribe $xy$ for type $A$
and any edge of $xyp$ for types $B,T$. A visited $p$ is \emph{active}.
A missing letter of a triple can be activated by changing $xy$ to $xpy$,
one edge prescribed and one free.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Claims 8\textendash 11. Berge triangles and quadrilaterals}{groupletters}
\begin{claim}\label{cl:letters}
A partial cycle visiting all identified letters lifts to a nested
pair. Every fully marked Berge cycle contains a double, and there
is no Berge triangle.
\end{claim}
\begin{claimproof}
Follow the displayed objects inside and the partial cycle outside,
using Table~\ref{tab:lift}. Write $c$ for the spare of an $A$,
$c,d$ for the points at $p$ in a $B$ or $T$, and $u,v$ for
the adjacent pair or two copies, with third copy $w$ if needed.
Contacts indicate where further edges meet $p$. The row for
$xc$ will also be used later.

\begin{table}[htbp]
\caption{Passages in the expansion of a displayed block.}\label{tab:lift}
\centering
$
\begin{array}{c|c|c|l}
 \text{type}&\text{passage and contacts}&\text{inside}&\text{outside}\\\hline
 A&xy,\ c\text{ absent}&xuvy&xvcuy\\
 A&xy,\ c\text{ present}&xvcuy&xuvy\\
 A&xc&xuy&xvuc\\
 B,T&xp,\ c&xuy&xvduc\\
 B,T&xy,\ c,c&xucvy&xvduy\text{ and }c\text{ at }p\\
 B,T&xy,\ c,d&xuy&xvy\text{ and }cud\text{ at }p\\
 T&xpy&xuy&xvcudwy\\
 T&yxp,\ c&xuy&yvxwduc
\end{array}
$
\end{table}
At a triple we can use $xpy$ even if $p$ was missed. Each
further prescribed triangle supplies up to two passages on distinct
members of its pair. This proves the lifting assertion. On a shortest
cycle of types $A,T$ alone, the spares are distinct and off the
cycle. Prescribing the corner edges and activating all triples
would therefore give a nested pair.

Suppose now that $xyz$ is a Berge triangle. At least two blocks
have four points, say those on $xy,yz$ with letters $p,q$.
Then $L=R-\{x,y,z\}$ is connected by $4$-connectivity of $F$,
since the deleted copies merely link identified points. No
unmerged vertex separates two identified letters in $L$. Together
with the corners it would separate their squares in $F$, contrary to
Claim~\ref{cl:core}.

Suppose first that $xz\in E(F)$. Add a path $xwz$ with $w$ new
to $R-y$, restoring $xc,zc$ in case of a prescribed triangle $xzc$.
A cycle through $w,p,q$ suffices. Replace $xwz$ by $xyz$ and
lift any restored edge. Both cannot occur since the cycle contains
$p,q$. For $xzc$ with neither edge used, keep disjoint paths on
the cycle from $x,z$ to $p,q$ and close by $pyq,xz$.

No unmerged vertex disconnects $L$ since a four-cut of $F$ cannot
contain $xz$. In $R$ both $x,z$ see $L$ by degree or free edges.
They have no common neighbour and neither sees the opposite pair
by Claims~\ref{cl:ordinary} and~\ref{cl:square}. Thus only $p,q$
could separate two surviving terminals among $w,p,q$. If $p$
separates $w,q$, deleting $y,z$ and the pair at $p$ in $F$
separates $x$ and its copies at $p$ from the square at $q$.
Any neighbour of $z$ in $L-p$ is separated from the same
square, since otherwise $w$ could reach $q$ via $z$. By
Claim~\ref{cl:core} the small component is a claw centred at $x$.
Its leaves, like the copies, see $y$ and both points at $p$, so none
sees $z$. This contradicts the fact that $z$ sees $L-p$.
The case of $q$ is symmetric.
By Lemma~\ref{lem:three-terminal}, failure gives a two-cut avoiding
$w,p,q$ and separating $p$ from $w,q$. Together with $x,y$ it
separates the two squares in $F$, since $z$ is cut or stays with $w$.

Now let all three blocks have four points. Relabel their letters
$p,q,r$ opposite $x,y,z$, respectively. A path from $x$ visiting
all three in $L$ and ending at $r$ closes by $ryzx$, and similarly
under permutation. If $p$ separates $q,r$ in $L$, the component
of $q$ in $L-p$ sees $y$, else deleting $x,z$ and the pair at
$p$ separates two squares. Through this component take a two-fan
from $q$ to $y,p$. A blocker could be neither end and would
separate $p,q$ in $L$. Continue from $p$ to $r$.

Otherwise some corner sees $L$, by a free edge or since otherwise
two corners and their common copies form a square of degree-four
vertices. Link that corner to a cycle through $p,q,r$ and follow
it to end at a letter other than its opposite. If no such cycle
exists, take the disjoint sets of Lemma~\ref{lem:three-terminal}.
Each sees its opposite corner, else its two neighbours and the
other two corners separate two squares. The resulting disjoint
paths close by $py,qz,rx$.
\end{claimproof}

For $w=|W|\le13$ the deficit $\sigma(W)=3w-\rho[W]$ satisfies
\begin{equation}\label{eq:early-deficit}
\begin{array}{c|rrrrrrrrr}
w&1&2&3&4&5&6&7&8&9\text{--}13\\\hline
\sigma\ge&3&5&7&9&10&12&13&14&15
\end{array}
\end{equation}
Without four-point blocks, one edge per object gives girth at least
five, whence $\rho[W]\le w\sqrt{w-1}/2$ by the Moore bound. At a four-point block $B$ of weight
$a$, the other objects meeting $B$ have disjoint outside parts
by triangle exclusion. Thus
$\rho[W]\le a+w-4+\rho[W\setminus B]$.
Induction leaves only $w=9$ with weight thirteen. Then $W\setminus B$
has weight five, an ordinary pentagon since every edge choice gives
a pentagon. Equality allows only ordinary edges or triples across
$B$. A triple needs three independent points of the pentagon, so
five edges cross. Two meet in $B$, giving a triangle or an ordinary
square.

Now $|V|\ge9$ by Claim~\ref{cl:core} without a four-point block,
and otherwise since such a block needs $4(4-a)$ outside points
and $\sigma(V)\le11$. Choose a smallest induced subsystem on
$h\ge9$ points of deficit at most fourteen. Hence $h\ge14$,
every proper subset of order at least nine has deficit at least
fifteen and deleting $1\le t\le h-9$ points costs at least $3t+1$.
At $B$ this gives $h\ge4+13-a$, so $h\ge15$ with a double.

Suppose this subsystem contains a Berge quadrilateral and form
$R$ as before. By linearity and triangle exclusion no further
object joins a corner to another corner or spare, and points of
a displayed object have disjoint further neighbourhoods. Replace
further four-point blocks by cliques except for doubles meeting
two identified letters. A shortest fully active partial cycle
still lifts. A triple supplies three passages, and three edges
of a replaced double allow bypassing a nonletter since it
contains at most one letter.

In a separation restore both points of each identified letter
together. Suppose we cut $s$ points and $j$ copies, with points
in each interior. Let $\beta$ be the displayed weight meeting
both interiors less that contained in the separator. The side
deficits satisfy
\begin{equation}\label{eq:quad-cut}
 \kappa:=3s+j+\beta\ge\sigma_1+\sigma_2-14
 \ge\min\{1+\sigma_1,1+\sigma_2,h+s-2\}.
\end{equation}
Indeed, a crossing further double costs both copies, giving the
first inequality by addition. Either one deficit reaches fifteen
or both orders lie in $[6,8]$, with each deficit exceeding its
order by at least six by \eqref{eq:early-deficit}.

An interior identified letter from a block of weight $a$ forces
side order at least $2+7-a-2\lfloor j/2\rfloor$, by deleting
its pair and counting disjoint further neighbourhoods. For $j=0$
an interior point off the displayed objects has at least four
neighbours on its side. At order five only objects incident
with that point occur. Thus for $j=0$ either kind of vertex
forces deficit at least eleven, twelve if the side contains
two points of a displayed object.

Let $k$ count the ordinary edges of the quadrilateral.

\Needspace{5\baselineskip}
\begin{claim}\label{cl:start4}
There is a partial cycle.
\end{claim}
\begin{claimproof}
Prescribe each block's corner edge in cyclic order $wxyz$.
This suffices for $k=0$. For $k=1,2$ the paths below suffice.
The last column bounds $\kappa$ in case of failure.
\[
\begin{array}{c|l|c}
 \text{ordinary edges}&\text{paths required}&\kappa\\ \hline
 wx & x\text{ to }w\text{ in }R-\{y,z\} &\le 6+5\\
 wx,yz &\text{two disjoint }\{x,y\},\{z,w\}\text{-paths in }R
 &\le\max\{3+6,6+4\}\\
 wx,wz &\text{a two-fan from }w\text{ to }x,z\text{ in }R-y
 &\le\max\{6+6,9+4\}
\end{array}
\]
By Menger's theorem, failure separates the ends after the indicated
deletions and, for $k=2$, one blocker $t$. Pad an empty cut by an
outside point. No copy blocks alone as its mate remains. Free
edges prevent triples from crossing. A double cannot cross with
both corners or its letter cut. Counting the other weights gives
the last column.

Each interior contains an identified letter or a further neighbour
of a surviving end. Indeed triples give free letters and other
ends need further neighbours. In row two a blocker misses a further
neighbour at a double or an $A$ by disjointness. Cutting a triple
letter leaves one too, as its corners cost at least seven to delete.
In row three $w$ has two further neighbours and $x,z$ cannot both
see just $t$ by ordinary edges, else they form an ordinary square
with $w$.

Thus $\kappa\ge12$ by \eqref{eq:quad-cut}, leaving row three.
The $x,z$ side contains $y$, giving deficit at least twelve.
An unmerged $t$ forces $\kappa=12$ and both double letters with
$w$, raising its deficit to twelve too, impossible. So $t$ is the
letter on $xy$, say. Both orders reach six by the neighbour counts.
Hence $\kappa\ge13$, placing the double letter on $yz$ with $w$.
That side has order at least eight. The other deficit reaches
thirteen even at order six, since besides the block on $xy$ and
$z$ it then has one point seeing at most one block member, giving
weight at most $3+2$. Thus $\kappa\ge14$, a contradiction.

For $k=3$ let $auvb$ be the ordinary path, $p$ the letter on $ab$.
Prescribe $ab$ and discard free edges, keeping $ap$ if $a$ lacks
a further neighbour, up to symmetry. Only a triple can require
this, at just one end by deletion. In the resulting graph $K$
corners have degree at least two and all others at least four.
For cuts of size at most two, $\kappa\le9+2$ if $p$ is cut
and $\kappa\le6+5$ otherwise, since $a,b$ stay together. One
interior thus contains only corners. Consecutive corners have
disjoint further neighbourhoods, so $K$ is $2$-connected and
two-cuts isolate degree-two corners, singly or as $a,b$.

Suppress these corners. The resulting graph is $3$-connected
since no two-cut separates surviving vertices. Require the
extension of $ab$ and the representatives of $u,v$. Their
suppression edges are independent when both present and distinct
from the extension by disjointness at consecutive corners.
Keep required edges over parallels and apply
Lemma~\ref{lem:three-edges}.

For three required edges at least one of $a,b$ survives, else
deleting all corners costs at most $3+3+2+4=12$. No parallel
arises by disjointness at $a,b$, the choice of free edges and
triangle exclusion at $u,v$. Deleting $u,v$ and $ab$ in $K$
isolates no vertex. A separation gives $\kappa\le6+3-1=8$
since $uv$ lies in the cut, impossible as both orders reach four.
Dropping any pendant suppressed end of $ab$ proves connectivity
after deleting the three edges.
\end{claimproof}

Choose by Claim~\ref{cl:start4} a partial cycle $C$ with most
active identified letters, say $a'$. Some are missing, all at
doubles, by Claim~\ref{cl:letters}. Minimize next the order
of a component $U$ of $R-V(C)$ containing one. Its $m$ missing
letters are \emph{sources} and its neighbours on $C$ are
\emph{hits}. Rerouting through $U$ while dropping only unhit
nonletters activates a source or shrinks $U$, as in
Lemma~\ref{lem:mincomp}.

Hence each \emph{gap}, a closed arc between successive letters
other than a prescription, has at most one hit. A hit at a source
corner inserts the source via $U$ by prescribing its edge to the
other corner. With $\ell$ displayed triangles there are
$r=k+a'\le4-m-\ell$ gaps. Count identified hits twice in the
total $t$. Write $K$ for the hit corners on two prescriptions,
$D$ for the hit identified letters on one, and $z$ for the
number of empty gaps. Charging hits to all incident gaps gives
\begin{equation}\label{eq:early-hit-count}
 t\le r-z+|D|+|K|,\qquad |D|\le r-z.
\end{equation}

\Needspace{5\baselineskip}
\begin{claim}\label{cl:hits4}
We have $K=\varnothing$, $z=0$ and $2\le |D|\le r\le3$.
No hit uses two gaps.
\end{claim}
\begin{claimproof}
We first show
\begin{equation}\label{eq:quad-hits}
 3t+2m+\ell\ge13+2\mathbf1_{\{a'>0\}}.
\end{equation}
For $t\le4$ cut the hits, including $j$ copies. Both interiors
contain points since source corners are not hit. We have $s=t-j$,
$\beta\le2m+\ell$ and $h\ge15$ since a double occurs.
By \eqref{eq:quad-cut},
\[
 3t+2m+\ell\ge\min\{1+\sigma_C,1+\sigma_U+2j,13+t\}.
\]
The source side has order at least $7-2\lfloor j/2\rfloor$.
Thus $\sigma_U+2j\ge14$ by \eqref{eq:early-deficit} except
possibly at order seven with $j=0$. Then the five further
neighbours of a source pair split into groups of two and three
since each member needs weight two and the pair needs five.
Only ordinary edges or a triple for the three attain equality.
Between groups only a matching fits by triangle and ordinary
square exclusion. Thus $\sigma_U\ge21-5-2=14$.

Also $\sigma_C\ge12$. At order at most five each gap needs an
extra point since retained copies cannot adjoin corners, so
$k\le1$ and a fifth point adds at most two. For $a'>0$ we have
$\sigma_C\ge14$. Only one active pair at order six or seven
needs checking. Two free gaps would repeat a prescription or
close a triangle, so $r=k+1\le2$. The corners and the pair
contain weight at most four. A seventh point adds at most three,
meeting at most two corners and one member of the pair, counting
any completed $A$. This proves \eqref{eq:quad-hits} since
$t\le1$ would give $3t+2m+\ell\le11$.

If $a'=0$, the $J=4-r-m$ nonsource prescriptions include all
$\ell$ triangles and $J>|K|$ when $K\ne\varnothing$, since
source corners are not hit. As $D=\varnothing$, $|K|\le2$,
\eqref{eq:early-hit-count} gives
\[
 3t+2m+\ell\le12-m+3|K|-3J+\ell\le11.
\]
Hence $a'>0$. Since $r+m+\ell\le4$, \eqref{eq:quad-hits} now
gives $t\ge r+2$, so $|D|+|K|\ge2+z$.

Put a source $q$ on $da$ in cyclic order $abcd$, with letters
$e,f,g$ on $ab,bc,cd$ when active. Read $P=C-da$ from $a$ to
$d$. If an active block prescribes $XY$ in this order and $X$
is hit, the omitted letter $v$ is hit or preceded by an empty gap
or a nonsource prescription. Indeed substitute $vY$, reversing
the forward arc from $v$ to $X$, through $da$ if necessary.
For a preceding source prescription move its end $v$ to its
source and join that source to $X$ through $U$. For a preceding
occupied gap join its hit to $X$ through $U$, dropping only the
unhit open arc to $v$. Either contradicts the choice of $C,U$.
Reflect this rotation for a hit at $Y$. Thus a hit on a
prescription joining $b,e$ forces an empty gap at $a$ and
excludes a hit at the other end. Likewise for $c,g$ at $d$.

Only $b,c$ can belong to $K$. If both do, then $bc$ and at least
one of $be,cg$ are prescribed to avoid closing on the corners.
Thus $z>0$ and $D=\varnothing$, impossible. Suppose $K=\{b\}$
by symmetry, so $e\notin D$.

If $z>0$, then $1+z\le|D|\le r-z\le3-z$ gives $r=3$, $z=1$
and $f,g\in D$. Both ends of $bf$ are hit. By rotation every
gap at $c$ is empty since $f,g$ occupy the others. Thus $cg$
is prescribed. The unique empty gap must meet $c,d$ and also
$a$ or $e$ by rotation at $b$, impossible.

Hence $z=0$, so $ab$ is prescribed. We cannot have both $f,g\in D$,
since then $bf,gd$ are prescribed and rotation at $bf$ forces
$c$ hit, using two more gaps. Thus $|D|=1$, with equality in
\eqref{eq:early-hit-count}. In particular no hit corner uses two
gaps. If $f\in D$, rotation at $bf$ forces $c$ hit on $cd$.
If $g\in D$, rotation at $gd$ forces $bc$ prescribed.
Thus $k=0$, $m=1$ and every prescription except $da$ has a hit
end. Each active letter outside $D$ is therefore hit on two
gaps by rotation. This gives $1+2(r-1)\le r$, so $r=1$, $t\le3$
and $\ell\le2$, contrary to \eqref{eq:quad-hits}.

Consequently $K=\varnothing$ and $2+z\le|D|\le r-z\le3-z$.
Thus $z=0$. If $|D|=2$, equality in \eqref{eq:early-hit-count}
excludes a hit on two gaps. Otherwise the three hits in $D$
already occupy all gaps.
\end{claimproof}

\Needspace{5\baselineskip}
\begin{claim}\label{cl:proj}
There is a linear system on $h\ge14$ points of Berge girth
at least five and weight at least $3h-14$ whose expansion
has no nested pair.
\end{claim}
\begin{claimproof}
It remains to exclude the quadrilateral. Keep the notation and
rotation of Claim~\ref{cl:hits4}. If $r=2$, both gaps are used
by $D$, so $a'=2$, $k=0$ and no corner is hit. There cannot be
two sources. Indeed, each of the two active prescriptions then
omits a corner incident with the other active prescription by
rotation. Both would have to omit the same common corner, a
contradiction.

Cut the two hit pairs. One lies on $ab$ or $cd$, so neither
of its points is among the five further neighbours of the
source pair by triangle exclusion. Thus the source side has
order at least nine. The other side has order at least eight.
At eight only a matching can join its pairs, giving weight at
most $6+2$. Both deficits reach fifteen, contrary to
$\kappa\le12+2+1$ in \eqref{eq:quad-cut}.

Thus $r=3$ and $m=1$. Take $e\in D$ by symmetry. Rotation
forces $ae$ and a prescription at $b$. If $f\in D$, we have
$bf$ in this order, since $fb$ forces hits at $b,c$ besides
$e,f$. Hence $c$ is hit or followed by a prescription, forcing
$cd$ or $cg$ in this order since $gc$ forbids a hit at $c$.
Otherwise $g\in D$ forces $gd$ and a prescription at $c$,
hence $bc$ since $cb$ forces hits at both $b,c$.
All four positions are prescribed, so $k=0$ and $e,f,g$ are
active.

In the case $ae,bc,gd$,
reflect to put $f$ before $b$. The gap between $f,b$ has
an interior hit $h_0$, since $f$ uses two gaps and a hit
at $b$ forces one at $f$. The following table gives the
exchanges. Bars denote old gaps or subarcs traversed in
either direction. Juxtaposition denotes prescriptions.
\[
\begin{array}{c|c@{\qquad}c|c}
 P&\text{new path}&P&\text{new path}\\\hline
 ae|bf|cg|d&e|bad|gcf&ae|cg|bf|d&ab|gd|fc|e\\
 ae|bf|g|cd&e|badg|cf&ae|g|bf|cd&f|cb|gdae\\
 ae|f|h_0|bc|gd&e|fc|gdab|h_0&&
\end{array}
\]
Close the new path through $U$ between the hit ends, using
$qa$ for an end $a$. Each discarded arc leaves its hit at a
retained end. This contradicts the choice of $C,U$ and
proves the claim.
\end{claimproof}

We continue with the system given by Claim~\ref{cl:proj}. From now on
$n$ denotes the number of points of the system under consideration,
and its \emph{deficit} is $3n-\rho$. We shall increase the Berge girth
by passing to smaller systems. Taking the subsystem induced by $W$
means keeping precisely the objects contained in $W$. This does not
decrease the Berge girth, and the new expansion is a subgraph of
the old one.

Given $N,c$, choose an induced subsystem of minimum order subject
to having at least $N$ points and deficit at most $c$. We call it
minimal for $(N,c)$. In this system we have
\begin{align}
 &n\ge N,\quad \rho\ge 3n-c,\quad
 \rho[W]\le3|W|-c-1 &&(N\le |W|<n),\label{eq:choice}\\
 &\rho(X)\ge3|X|+1 &&(1\le |X|\le n-N).\label{eq:wt-loss}
\end{align}
Indeed, the last inequality follows by taking $W=V\setminus X$.
For a partition $A,S,Y$ with both $A,Y$ nonempty let $p$ be the
weight of the objects meeting both $A$ and $Y$, less $\rho[S]$.
If both sides have order at least $N$, then
\[
 3n-c\le \rho[A\cup S]+\rho[Y\cup S]+p
        \le 3n+3|S|-2c-2+p .
\]
Consequently
\begin{equation}\label{eq:cutprinciple}
 3|S|+p\le c+1 \quad\Longrightarrow\quad
                  \min\{|A\cup S|,|Y\cup S|\}<N .
\end{equation}
This observation allows some of the displayed objects to meet both
interiors.

We shall also use two simple properties of the system. First, fix
a shortest Berge cycle of length $g$. A further triple of type $T$
incident with a point of weight four may be replaced by the three
ordinary edges of a star centred there. This preserves the weight.
Each new cycle of length $g$ projects to a cycle of length $g$
before the replacement. Indeed, two successive edges in the star
would shorten the projected cycle. Thus projection preserves the
number of doubles and cannot decrease the number of marks. We only use this operation off the fixed inner cycle.
A star edge of the outer cycle lifts by subdivision through a
copy, using different copies for different edges. The inner
cycle is unchanged.

For this operation it suffices to check the proper-set bound in
\eqref{eq:choice} at order $N$. A smallest violating proper set
would have to contain the centre and miss a leaf. Removing the
centre costs at most three, since its incident weight was four.
Thus the resulting set would still violate the bound if its order
were at least $N$. We repeat the operation when needed, until each
point of every further triple has incident weight at least five.

Second, let $Q$ be the union of the object cliques. Suppose $Q[D]$
has a spanning tree of diameter at most $g-3$. The incidence graph
of the objects meeting $D$ and all their points is a tree. To see
this, root it at the centre of the spanning tree, or at the object
containing its central edge if the diameter is odd. Each tree edge
takes two incidence steps. Thus the points of $D$ are within $g-3$
steps of the root and all other vertices within $g-1$. A nontree
edge in a breadth-first search would give a cycle of length less
than $2g$. Counting edges in the incidence tree now gives
\begin{equation}\label{eq:diam}
 |\partial_Q D|=\rho(D)+1-|D|+e\ge 2|D|+2+e
                   \qquad(1\le |D|\le n-N),
\end{equation}
where $e$ counts objects of types $A,B$ meeting $D$. These are
precisely the objects for which $|B|-1-k_B=1$.

Consider a system with no nested pair in its expansion. If all
shortest Berge cycles of length $g$ are fully marked, each has
a double by Claim~\ref{cl:letters}. Its objects cover at least
$2g+1$ points and lose at least one unit of weight in comparison
with their spanning trees. By Lemma~\ref{lem:full}, any induced
subsystem on $j$ points containing such a cycle has weight
\begin{equation}\label{eq:full}
                     \rho\le j-1+U_g(j-2g-1).
\end{equation}

\Needspace{6\baselineskip}
\pdfbookmark[2]{Claims 12\textendash 13. Separations and insertion}{groupcut6}
\begin{claim}\label{cl:cut6}
Suppose \eqref{eq:choice} holds with Berge girth at least $g$.
For $(g,N,c)=(5,14,18)$ we have $n\ge24$, with equality only
for ordinary graphs. For $(g,N,c)=(6,21,26)$ we have $n\ge33$,
increasing to $39$ in the presence of a block and $42$ in the
presence of a double. The same order bounds at six hold for
$c=30$ if every Berge hexagon is fully marked.

For the first two parameter choices, every separation of $Q$
of order $s\le3g-9$ with nonempty interiors has an interior of
order at most $\lfloor(s-2)/2\rfloor$.
\end{claim}
\begin{claimproof}
At five the order assertion follows from Lemma~\ref{lem:fiveorders},
as every three-point object has weight one. Consider $g=6$.
For $c=30$ in the absence of a Berge hexagon, the endpoint test
gives $M_7(6-60/n)>n$ on $[21,32]$. If there is a Berge hexagon,
\eqref{eq:full} gives
$\rho\le n-1+U_6(n-13)\le3n-31$ for $21\le n\le24$.
When $c=26$, tree replacement and Lemma~\ref{lem:plane} give
$n\ge26$. Hence in all cases \eqref{eq:wt-loss} applies to sets
of at most four points.

Root the incidence graph at a block $B$. Its ball of radius five
is a tree since the girth is at least twelve. For an object
$E\ne B$ meeting $B$, put $X=E\setminus B$. The branch through
$E$ contributes at least
\[
          |X|+\rho(X)-k_E\ge4|X|+1-k_E
\]
points outside $B$, at least $4k_E$ except for a triple, when the
bound is ten.
Put $W=\rho(B)-k_B\ge3|B|+1-k_B$. If $q$ of these objects
are triples, we have
\[
                     n\ge |B|+4W-2q,\qquad 3q\le W .
\]
Taking $B$ to be a double gives $W\ge11$ and $n\ge42$.
If there are triples but no doubles, the incidence graph of the
triples is a forest by Claim~\ref{cl:letters}. Thus we may choose
a triple $B$ with at most one point belonging to other triples.
Its other three points need distinct further objects. Hence
$W\ge10$ and $3q\le W-3$, giving $n\ge40$.
If the only blocks have type $A$, then $W\ge9$, $q=0$ and
$n\ge39$.

Finally, with no block and $n\le32$, only $c=26$ is possible.
By Lemma~\ref{lem:plane} we must have the unique extremal graph
of order $26$. To describe it, take two copies of $\mathbb Z_{13}$
and join them by the matchings $i\mapsto i+s$ for
$s\in\{0,1,3,9\}$. All twelve ordered nonzero differences are
distinct, so the graph has no square. It is bipartite and has
$52$ edges, identifying it by uniqueness. Any two matchings form
a Hamilton cycle since the difference of their shifts generates
$\mathbb Z_{13}$. Pairing the four matchings gives a nested pair.

For the separation assertion take a side of order below $N$ by
\eqref{eq:cutprinciple} and denote its interior by $D$. The
side has weight at most $21$ or $34$ according as $g=5$ or $6$.
Thus $|D|\le6$ or $11$, respectively, by \eqref{eq:wt-loss}
applied to seven or twelve points. At five, stars centred in
$D$ give at least $3|D|+1$ edges covered by $D$, so $|D|\le2$
by \eqref{eq:pairs}. For an adjacent pair \eqref{eq:diam}
requires six neighbours, and a nonadjacent pair needs seven.
A singleton needs four. This settles $g=5$.

Now let $g=6$. Apply Lemma~\ref{lem:tree-block} to $D$ with $a=3$. Each interior
component of order $j$ meets at least $3j+1$ edges, by
\eqref{eq:wt-loss} applied to the component. By Lemma~\ref{lem:sides6}
we have $j\le4$. Each component is therefore a tree with at least
$2j+2$ distinct boundary neighbours, since two vertices sharing
one give a cycle of length at most five. Thus $j\le3$.

If $D$ is disconnected, let its largest component have order $k$
and another have order $j$. A vertex of the latter shares at most
$\lceil k/2\rceil$ boundary neighbours with the former, since their
attachments in the tree are distinct and independent. Hence
\[
 9\ge s\ge2k+4+j(2-\lceil k/2\rceil).
\]
It follows that $k\le2$ and every other component is a singleton.
Adjoin $t=\min\{4-k,|D|-k\}$ such vertices. Each shares at most
one neighbour with each earlier component, so
$s\ge2k+2+3t-\binom t2\ge2(k+t)+2$.
Thus $k+t\le3$ and $k+t=|D|$, as required.
\end{claimproof}

We first show how to insert an omitted corner of a shortest Berge
cycle $C$ of length $g$.
Assume \eqref{eq:choice} with $(g,N,c)=(5,14,18)$ or $(6,21,26)$.
We distinguish two cases.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item All edges of $C$ are ordinary, and no Berge $g$-cycle contains
both an ordinary edge and a four-point object.
\item The cycle $C$ consists of the ordinary path $xabcdy$ and a block
$B=\{x,y\}\cup P$. Every Berge hexagon containing an ordinary edge
has at most one block.
\end{enumerate}
By Claim~\ref{cl:cut6},
$n\ge24$ at five and $n\ge33$ at six. Replace further triples at
points of incident weight four by stars as above. The order-$N$
test follows from Lemmas~\ref{lem:fiveorders} and~\ref{lem:plane}.
Write $Q$ for the union of the cliques of all objects after replacement.
Let $H$ consist of the further cliques, identifying $P$ to $q$ in (ii).

Call the points of displayed objects \emph{special}, and the corners
incident with two ordinary edges \emph{terminals}. Each terminal has
degree at least two in $H$. The special points are independent in $H$
and have disjoint neighbourhoods. Every quadrilateral of $H$ lies in
one clique, since a change of spare at $q$ would give a Berge cycle
of length at most five. A path of length three between special points
closes along a shortest displayed arc to a Berge $g$-cycle. At six
its ends have displayed distance three, and in (ii) we may take the
arc through $B$. Such a path uses neither four-point objects nor
new star edges, since projection would otherwise give a forbidden
$g$-cycle. In (ii) all three edges are originally ordinary.

In (ii) take $d_H(x)\ge d_H(y)$ and prescribe $xy$.
If $d_H(y)=0$, then $B$ is a triple and $d_H(x)>0$ by
\eqref{eq:wt-loss}. In this case omit $y$ and prescribe $xq$,
to be replaced later by $xyq$. Denote by $\widehat H$ the graph
obtained by adding the prescribed edge to $H$, with $\widehat H=H$
in (i). All degrees below count only further neighbours.

By Claim~\ref{cl:cut6}, a separation of $Q$ of order at most
$3g-9$ has an interior of size at most $g-3$, and one of size at
most two if its order is at most $g+1$.

Delete a set $X$ of $r$ terminals and omit one further terminal $w$.
We require the remaining terminals and the prescribed edge, if present.
Let $k$ be the number of these requirements and suppose $k\ge4$.
Thus $k=g-1-r$ in (i), while $k=4$ and $r=0$ in (ii).
A cycle in $\widehat H-X-w$ meeting all $k$ requirements is called
a \emph{witness}. A neighbour of $w$ missed by a witness is
\emph{hidden} from it.

\Needspace{5\baselineskip}
\begin{claim}\label{cl:hidden}
Suppose a witness exists. If it misses two neighbours of $w$ or
$d_H(w)\ge3$, then some cycle in $\widehat H-X$ meets all $k$
requirements and contains $w$.
\end{claim}
\begin{claimproof}
First suppose that two neighbours are hidden.
If insertion fails, let $a,b$ be two such neighbours and put
$D=N_H(w)$, $D_0=D\setminus\{a,b\}$ and $t=|D_0|$.
In $\widehat H-X-w$ add $ab$ and join $a,b$ to all of $D_0$.
Split each required terminal into adjacent twins, prescribing their
edge. A cycle through these $k$ prescribed edges and $ab$ would
suffice. Indeed, identify the twins and replace the maximal stretch
in $D$ containing $ab$ by a path through $w$. This removes all the
added edges at $a,b$.

Apply Lemma~\ref{lem:jump} and write $Z$ for the resulting cycle,
$F_a,F_b$ for the two frontiers and $f_i=|F_i|$ for $i=a,b$.
We have $f_a+f_b\le2k$, and a gap used by both frontiers contains
only one frontier point, common to both. For $i=a,b$ delete $F_i$
and the other source. Let $W_i$ be the union of the components
containing $i$ or meeting the strict interiors of its intervals.
These interiors form precisely $W_i\cap V(Z)$.
Every point of $D_0$ either belongs to both frontiers on $Z$ or lies
in both regions off $Z$.

We first show that $f_i\le k$ implies $|W_i|\le2$, with equality
possible only in (i) at six. We measure regions and boundaries in $Q$,
undoing splits and identifications. Reserve two further neighbours
of each required terminal and one of each prescribed end in (ii).
These $2k$ points are distinct and miss $D$. If a reserved point
lies in the region, the corresponding prescribed end lies on the
frontier. For a terminal this costs both twins, since they have
identical neighbours. Thus at least $2k-f_i\ge4$ reserved points
remain beyond the boundary.
In (i) we have
\[
 |\partial_Q W_i|\le f_i+2+r\le g+1,
\]
allowing for $w$, the other source and $X$. In (ii) include $w$
in the region and allow for its two neighbours on $C$ and the other
source. Restoring $P$ costs one extra point when $q$ is cut and at
most two for $x,y$ when $q$ is inside. Thus
$|\partial_Q(W_i\cup\{w\})|\le f_i+3+2\le9$.
The preceding separation bound gives $|W_i|\le2$ in either case.

If $W_i=\{i,u\}$, then $u\in D_0$ or $iu\in E(Q)$.
Indeed, otherwise $u$ is the only strict interior point.
The first interval acquiring $u$ has both ends adjacent to $i$,
giving a quadrilateral in one clique. Thus in (ii) the pair misses
$P$ and sees at most one spare. Adjoining $w$ and applying
\eqref{eq:diam}, we obtain
\[
 8\le|\partial_Q(W_i\cup\{w\})|\le f_i+3+r\le k+3+r\le8 .
\]
Equality requires (i), $g=6$ and $f_i=k$. No twins are cut, and
the objects meeting the three points all have full weight, totalling ten.

We next show that $D_0\subseteq V(Z)$ and $f_a,f_b\le k$.
For $v\in D$ call its neighbours outside $D\cup\{w\}$ external.
Their sets are pairwise disjoint by girth. When all external neighbours
are frontier points with no strict interior between them, they use
at least two gaps, and at least three if the object on $wv$ has
weight one. Indeed their objects supply at least two or three units,
respectively. Only consecutive points of one object can share a gap.
A four-point object needs two gaps, and the star replacement prevents
a lone triple from supplying all three units in the latter case.

Assume $f_a\le f_b$. If some point of $D_0$ lies off $Z$, then
$W_a$ is a pair. Hence $f_a=f_b=k$ and the two regions are pairs
sharing that point. Its external neighbours need two common gaps
and those of $a,b$ need two more each, impossible.
If $f_b>k$, then $f_a<k$ and $W_a=\{a\}$. This frontier uses at
least $h=\max\{3,t+2\}$ gaps, since $t=0$ forces both edges at
$w$ in $H$ to be ordinary by \eqref{eq:wt-loss}. Thus $F=F_a\cup F_b$ satisfies
\[
 |F|\le f_a+2(k-h)\le3k-7.
\]
Together with $w$ and $X$ it separates $W_b\cup\{a\}$ at cost at
most $3g-9$, allowing two extra points for $P$ in (ii).
Beyond the boundary lie at least $2k-|F|\ge2$ reserved points and
at least two terminals, since $F_a$ has no special point and
$|F\setminus F_a|\le2(k-h)$. Thus $|W_b|\le g-4$.
As in the argument for a pair above, a second point of $W_b$
must see $b$.
A shared frontier point outside $D_0$ would now close a cycle in
fewer than $g$ objects through $a,w,b$. But without such a point
$f_b\le t+2(k-h)\le k$, a contradiction.

In fact both regions are singletons. For a pair $\{i,u\}$ we now
have $u\notin D$. Of the ten units meeting $\{w,i,u\}$, exactly
$t+4$ meet $w$. If $iu$ is ordinary, at least two more meet $i$
off $wi$, and at least three more meet $u$ off $iu$.
For a triple on $iu$ the two lower bounds are three and two,
by star replacement. The bound at $i$ increases by one if $wi$
is ordinary. Hence $t\le1$, and $wi$ belongs to a triple if $t=1$.
In either case equality holds throughout, so the only possible
triple off $w$ is the one on $iu$. Two frontier points in one
gap require such a triple, since they are consecutive or flank
the only strict interior point and close a short cycle through
the pair. Thus the pair needs at least $k-1$ gaps.

If $W_a$ is a pair, say, then $|F_a\cup F_b|\le k+2$, since
only one gap can contribute new points of $F_b$. Neither frontier
cuts twins, by equality for a pair and disjoint neighbourhoods
for a singleton. Cutting this union, $X$ and the two neighbours
of $w$ on $C$ therefore separates $W_a\cup W_b\cup\{w\}$ from
the $k$ required terminals. Both interiors have at least four
points and the cut has order at most $k+4+r=9$, contrary to
Claim~\ref{cl:cut6}.

Two singletons use $t$ common gaps
and at least two private gaps each, three for weight one at $w$.
It follows that $k=5$, $t=1$ and $U=D\cup\{w\}$ is a single
four-point object.

Only case (i) at six remains. Choose afresh a shortest witness $Z$
missing at least two neighbours of the omitted terminal, allowing
$w$ to vary. Write $D=\{a,b,c\}$ with $a,b$ hidden. The new
$Z$ need not be the cycle previously supplied by Lemma~\ref{lem:jump}.
Suppose two hidden neighbours have a path off $Z$ avoiding all
edges and other points of $U$. A shortest such path $P'$ has at
least six vertices by girth. For each closed gap of $Z$, two
disjoint paths in $H-w$ from the ends of $P'$ first reaching $Z$
in that gap would insert $w$. By Menger's theorem one vertex
blocks these paths to the gap. Let $S$ collect the at most five
blockers. Every component of $H-w-S$ meeting $P'$ misses $Z$.
Otherwise a first contact could be reached along $P'$ from
one end avoiding the blocker for its gap.
The union of these components has boundary at most six in $Q$
and hence order at most two, since $|Z|\ge15$. Together with $S$
it contains all of $P'$ and at most one further point. But $V(P')$ induces a cycle in $Q-w$ by minimality. Each
vertex has degree at least four there. Indeed the ends retain
their two neighbours in $U-w$ and have external weight at least
$7-\rho(\{w\})\ge2$. Thus any vertex of $P'-S$ forces two
further points, a contradiction.

If $c$ lies on $Z$, the separation just proved allows us to apply
Lemma~\ref{lem:jump} to $Z$ itself. By the singleton count each
of the four gaps missing $c$ contains a direct contact.
Choose such a contact $p$ of $a$, say, in a gap adjacent to the
one containing $c$. Replace the arc from $c$ to $p$ through the
intervening terminal $z$ by $cwap$. Neither $c$ nor $p$ sees $z$,
by disjoint neighbourhoods and the three-edge path $wapz$ that
would otherwise use $U$. This gives a shorter witness missing
both old neighbours of $z$ on $Z$.

Finally suppose that all three neighbours are hidden. Delete the
edges of $U$ and form a frontier from each source in $D$ avoiding
the other two. For each pair, deleting the third and adding the
pair edge allows Lemma~\ref{lem:jump} on this same $Z$.
When $f_i\le5$, the cut around $W_i\cup\{w\}$ has size at most
$f_i+4$. Claim~\ref{cl:cut6} and the same reservation as above give
$2|W_i|\le f_i$. Thus each such region is a singleton or an
adjacent pair. It needs at least two gaps, and two such regions
cannot share a gap, since the edge between their sources would
close a cycle in at most five objects.

At least two frontiers have size at most five. Therefore every gap
contributes at most two points in total to the three frontiers.
A frontier of size at least six leaves only two points each for
the other two, say those from $a,b$. Their regions are singletons,
so $\rho(\{w,a,b\})\le5+2+2<10$, contrary to \eqref{eq:wt-loss}.
Otherwise the three regions need six gaps. This completes the
proof when two neighbours are hidden.

Suppose now that $d_H(w)\ge3$ and insertion fails. Among all
witnesses choose $Z$ minimizing the order of the component $D$
of $w$ outside $Z$. Call $Z$ the rim.
By Lemma~\ref{lem:mincomp}, cutting the contacts gives a boundary
of size at most $k+2+r$, counting $X$ and the two neighbours of
$w$ on $C$, with the previous allowances for $P$ in (ii).
A terminal contact costs two, so at least $k$ reserved points
remain beyond the boundary. Thus $|D|\le2$. Indeed in (ii) a set
of three would require $q$ inside, whereas $w$ cannot reach $P$
in two steps.

We choose contacts in two adjacent gaps flanking a terminal $z$.
If $D=\{w\}$, three contacts suffice, even when the prescribed
edge interrupts the cyclic order of the four gaps in (ii).
Otherwise $D=\{w,u\}$ and neither point sees another special point
by disjoint neighbourhoods. By \eqref{eq:diam} we have at least
four contacts besides the two neighbours of $w$ on $C$.
Some see $w$ directly and some only via $u$, since $u$ meets
a second object. Among four occupied gaps out of at most five
there are two adjacent ones with contacts of different kinds.
With four gaps all occupied, there are at least two changes of
kind, so we can avoid the prescribed edge. Unless $wu$ lies in
a triple there are at least five contacts. Indeed an incident $A$
or $B$ supplies the extra unit in \eqref{eq:diam}, and otherwise
$\rho(D)\ge5+4-1=8$. We can then also avoid the terminal opposite $w$.

Neither selected contact sees $z$, by disjoint neighbourhoods
for a direct contact and the three-edge path restriction for
an indirect one. Replacing the intervening arc by the path
through $D$ yields a witness missing both old neighbours of $z$
on the rim. The first part of the proof now applies with $z$ in place of $w$.
\end{claimproof}

Before treating the last four requirements in (i),(ii), we
handle several marks. The construction works for $5\le g\le8$.
Write the objects of a shortest Berge cycle as
$C_i=\{t_i,t_{i+1}\}\cup Q_i$ of weight $a_i$ (indices modulo $g$).
The main points $V_C=\{t_0,\ldots,t_{g-1}\}$ and members of $Q_i$
are special, all other points ordinary. Count $k$ ordinary edges,
$m=g-k$ marks and $\beta$ doubles. In the further cliques identify
each nonempty $Q_i$ to $q_i$, obtaining $H$.

At each mark on $x,y$ in either order prescribe $xy$ or $xq_i$,
also allowing $yxq_i$ for a triple. We seek a cycle using these
passages and visiting all main points and double groups. A shortest
one uses at most two edges per further clique, since three would
be consecutive with a bypassable ordinary internal point. Thus
the lifting rules give a nested pair, activating missing triple
groups and using displayed ordinary edges inside. In particular
$k=0$ requires a double.

Displayed distances between special points are at most
$\lfloor g/2\rfloor+1\le g-2$. Hence they are independent in $H$
and share neighbours only at distance at least $g-2$.
At five an ordinary point sees at most two special points, at
most one main. At six only opposite groups share neighbours,
their two-step links matching members by girth. At seven and
eight special neighbourhoods are disjoint.

Assume \eqref{eq:choice}, $n-N\ge g$ and $0\le k\le4$.
Also allow $k=5$ at six if $C_0$ is a double and a cycle
through $t_0t_1$ and all main points is given.
By \eqref{eq:wt-loss},
\[
 d_H(q_i)\ge3|Q_i|+1-a_i\quad(Q_i\ne\varnothing),
 \qquad d_H(t_i)\ge4-a_{i-1}-a_i .
\]

For $k>0$ prescribe the main paths along the $b$ maximal runs
of marks, with internal points $J$. At any end $x$ without a
further neighbour, the end mark is a triple. Extend $yx$ to
$yxq_i$ (a \emph{reversal}). Reversing one triple twice would
leave its ends incident with only five units. Compress each path
to a prescribed edge, giving $k$ requirements including the $k-b$
free main points.

For $k=0$ choose $t_0$ with a further neighbour, possible since
$\rho(V_C)>3g$. For $\beta\ge g-1$ choose it between doubles,
since at least $2\beta-g$ such corners meet only $2\beta$
displayed units. Put $b=0$, $J=V_C\setminus\{t_0\}$ and compress
$q_0t_1\cdots t_{g-1}t_0$ to a prescribed edge.
A cycle meeting these compressed requirements is \emph{initial}.

For $k\le1$ seek a further path between prescribed ends.
For $2\le k\le4$ suppress free points of degree two, prescribing
their edges. At four replace free points of degree three by
triangles with one prescribed edge each and split the rest into
matched twins. Contract run ends of further degree below $k-1$
(necessarily unreversed) to neighbours. Prefer prescribed
parallel edges. Main neighbourhoods are disjoint, so prescriptions
remain independent. Test $k$-connectivity for $k=2,3$, also
connectivity after deleting three prescribed edges when present.
Apply $2$-connectivity or Lemma~\ref{lem:three-edges} on success.
At four use Lemma~\ref{lem:fourprescribed}. Undo contractions
and suppressions, routing triangle stretches through free points.

Keeping only path compression, insert doubles as new requirements,
run ends first. At $k=0$ skip $q_0$, starting with $q_{g-1}$
if a double. Call inserted doubles \emph{old}. If insertion of
$q_i$ fails, Lemma~\ref{lem:mincomp} gives a rim whose contacts
separate $q_i$ from it at cost at most $d$, the current number of
requirements. Prescribed vertices, including old doubles, cost
two, other contacts one. On the last insertion at five or six
restore omitted main ends of $C_i$ as targets. A path from $q_i$
first reaching such an end $y$ replaces $xy$ by $xq_i$ followed
by the path.

For either failure expand groups to their original sizes. Write
$S$ for the cut, $W$ for either interior, $X$ for its ordinary
points, $s=|S|$, $w=|W|$, $x=|X|$, and $r$ for the number of
ordinary cut points.

Initially cut $J$. For $k\le1$ separate prescribed ends.
For $2\le k\le4$ cut $k-1$ more vertices, padding while keeping
two vertices separated (prescribed ends at four). Restore free
points with surviving twins or clique neighbours, cutting a point
if both twins are cut. Reversed or contracted ends follow their
representatives. A contracted end with cut representative follows
its sole remaining neighbour, or its partner if isolated and
possible. Thus runs split only for $k=1$ or $k=4$, $r>0$.

In the three-edge deletion test cut $J$ and free main points.
Suppression joins nonadjacent neighbours by weight and girth.
Reversal or contraction extends each end by at most one, so a
parallel further edge requires a run of length $g-3$. At most
one qualifies, none at $g\ge7$ by the shorter displayed arc.
A further block still joins its ends through a third point
distinct from deleted main points by disjoint neighbourhoods.
Thus at most $\eta$ further units cross, with $\eta=1$ for this
test at five or six and zero otherwise.

Initially take a component on the smaller side, containing a
surviving prescribed end at four. Place unforced points opposite
unless completing a run. Then $x>0$. Indeed surviving free points
need $k$ neighbours, reversed ends four and uncontracted ends
$\max\{1,k-1\}$ besides a cut partner or its disjoint neighbours.
Other groups need three and alone are irrelevant at four.
At $k=0$ both ends have further neighbours. In the deletion test
$r=0$.

At insertion cut $J$ and the contacts except restored targets.
Opposite the component of the source $q_i$ place targets, surviving
requirements and reversed ends. Counting one unit per prescribed
edge end, $2d-(d-r)=d+r$ or more units survive there.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Claims 14\textendash 17. Berge pentagons and hexagons}{groupsmallcutcost}
\begin{claim}\label{cl:smallcutcost}
Each cut has a side of order $u=w+s<N$ for
\[
 (g,N,c)=(5,14,18),\ (5,17,24),\ (6,21,26),\ (6,21,30)
\]
or $g\in\{7,8\}$ and $c\ge6g-2$. The second and fourth choices
require $k=0$.
\end{claim}
\begin{claimproof}
Let $C_\times$ be the displayed weight crossing between interiors
less that contained in $S$. By \eqref{eq:cutprinciple} it suffices
that $P=3s+C_\times+\eta\le c+1$.

Initially at $k=0$, $s=g-1$ and only $C_0,C_{g-1}$ can cross.
In the deletion test $s\le g-2$ and displayed weight is at most
$3+3m$. Otherwise allow three per cut vertex and $3m+k$ displayed
units. Expanding a cut group costs at most three extra, six at a
reversal. On a nonsingleton run its mark offsets this since at
most one point remains outside $S$, none at a reversal. Each
internal mark saves at least two even with its group cut.
Each singleton run costs at most three extra, at most two for
$k\le3$ since then only a cut reversal can add cost and saves
at least one on the adjacent ordinary edge. With $z$ singleton
runs and $m-2b+z$ internal marks,
\[
\begin{aligned}
 P&\le3(g-b-1)+3m+k-2(m-2b+z)+(2+\mathbf1_{\{k=4\}})z\\
  &=4g-3+b+\mathbf1_{\{k=4\}}z\le6g-11\le c+1,
\end{aligned}
\]
as $b\le\lfloor g/2\rfloor\le2(g-4)$ and at four $b+z\le2m$.

At insertion let $R$ count restored main ends and $h$ unprocessed
marks with both ends omitted, including the source if eligible.
Three per omission or contact unit covers old doubles, with one
fewer omission paying for $Q_0$ at $k=0$. Allow two for the
source and three per other unprocessed mark for crossing or
restoration. Each mark counted by $h$ saves two since it cannot
cross and lies in $S$ if cut. Hence
\[
 P\le3(m-b-R+d)+2+3(g-1-d)-2h
   =6g-1-3(k+b+R)-2h .
\]
For $k>0$ the required saving is $6g-2-c-3(k+b)$.
This is positive only for $(g,k,b)=(5,1,1),(5,2,1),(6,1,1)$,
when it is $4,1,2$, respectively. Before the last insertion
$h\ge\min\{2,m-2\}$ since run ends come first. At the last
$R\ge1$, with $h\ge1$ if $R=1$ and $m\ge4$.
At $k=0$ it suffices that $R\ge2$ or $h\ge2$. Initially
$h\ge g-3$ if $R<2$. Thereafter remaining doubles are internal,
so two remain or the last restores both ends.
\end{claimproof}

On a side of order $u<N$ let $Y$ comprise $X$ and the groups
in $W$, including $e$ double groups. Put $t=|Y|$, $j=t+r$,
$L_g(j)=2j+1-U_g(j)$. Retain $Y$ and the ordinary cut points.
Keep the pair edge of each two-point group in $Y$, losing at
most $t-x-e$ displayed units. Replace further objects meeting
$Y$ by stars centred there. Besides $\eta$, losses are edges
from $X$ to main points or cut groups, at most $x+\ell$ if
$\ell$ points lose two. The remaining graph has girth at least
$g$ and cover $Y$, giving
\begin{equation}\label{eq:common}
\begin{aligned}
 \rho(Y)-t+e&\le U_g(j)+\ell+\eta,\\
 L_g(j)+e&\le2r+\ell+\eta &&\text{if }\rho(Y)\ge3t+1 .
\end{aligned}
\end{equation}
At seven and eight $\ell=\eta=0$.

\Needspace{5\baselineskip}
\begin{claim}\label{cl:singleton}
No initial cut has $k=4$, $Y=X=\{v\}$ and $r=3$, or at five
$r=2$ with $v$ seeing a cut group and its opposite main point.
\end{claim}
\begin{claimproof}
To reach or represent a surviving prescribed end, $v$ sees an
interior main point $z$. At $r=2$ this is the free point opposite
the cut group. At $r=3$ no other special neighbour is available.
Thus $v$ sees all ordinary cut points and has degree four in $Q$,
forcing types $O,T$ by weight.

If $z$ is free, its other further neighbours all see $v$, so
girth puts them in the object on $vz$. Thus
$\rho(\{v,z\})=4+2<7$, against \eqref{eq:wt-loss}.
Otherwise its run partner has displayed distance at most $g-4$.
A reversed representative lies outside. An unreversed partner
can neither lie inside nor contract to a cut neighbour of $v$
by girth through $vz$. Thus the run splits and $z$ contracts
to a cut point. This common neighbour of $z,v$ forces a triple,
impossible at further degree below three.
\end{claimproof}

\Needspace{5\baselineskip}
\begin{claim}\label{cl:cuts}
Assume \eqref{eq:choice} and no nested pair in the expansion.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item At $(g,N,c)=(5,14,18)$ we have $k=0$ or $5$.
\item At $(5,17,24)$, if a Berge pentagon exists, one uses an
ordinary edge.
\item At $(6,21,26)$ with $n\ge39$ we have $k=0$ or $k\ge5$.
For $k=5$ with $C_0$ a double, no cycle in $H+t_0t_1$
uses $t_0t_1$ and visits all main points.
\item At $(6,21,30)$ with $n\ge42$, if all Berge hexagons are
fully marked, none exists.
\end{enumerate}
\end{claim}
\begin{claimproof}
Suppose otherwise. In (i) a block occurs, so $n\ge25$ by
Lemma~\ref{lem:fiveorders}. In (ii) all pentagons are fully
marked. Subsystems of order $j$ have weight at most $U_6(j)$
without a pentagon, $j-1+U_5(j-11)$ otherwise by \eqref{eq:full}.
The latter is no larger for $11\le j\le16$, and both are at most
$3j-25$ for $17\le j\le29$, so $n\ge30$. Thus $n-N\ge g$
throughout.

The construction must fail, with an initial cycle given at
$k=5$ in (iii). Take a small side by Claim~\ref{cl:smallcutcost}.
Write $i=x+r$. At insertion opposite the source the surviving
main points need their cost in distinct ordinary neighbours.
At six these see no group, and required groups need twice their
cost in neighbours shared at most twice. Thus $i\ge d+r$.
At five each member of a surviving $Q_h$ shares at most one
neighbour with main points, at the opposite corner. This leaves
$2|Q_h|+1-a_h$ or more neighbours, exceeding its cost.
Thus $i>(d+r)/2\ge r$, and $x>0$ on both sides since the
source needs five neighbours and $r\le4$.

The bounds on $U_g$ give $L_g(j)\ge\min\{j+2,g+1\}$ for
$1\le j\le13$ at five and $1\le j\le20$ at six.
Here $L_5(j)=6$ only for $j=4,5,10,13$ and
$L_6(j)\ge8$ for $7\le j\le17$.

In (ii), $i\le13$ since $u\le16$ and even the source side
includes its pair and an omitted main point. Adjoin to $X$ any
$a$ double groups in $W$ with $2a\le r$. Then
$x+2a\le i\le13\le n-N$. Charging attachments as in
Lemma~\ref{lem:full} costs at most one per ordinary point, giving
\[
 3(x+2a)+1\le U_5(i)+i+2a,\qquad L_5(i)+4a\le3r.
\]
With $a=0$ we get $r\ge2$, hence insertion. Both sides retain
doubles since at most $d-r$ units are cut and only $q_0$ among
required groups could be a nondouble. Thus $i\ge5$ and $a=1$
gives $10\le3r$, forcing $r=d=4$.

At $r=4$ all pentagon marks are doubles by $d=4$
and the choice of $C_0$ for $k=0$, $\beta\ge4$. Only the source
mark can cross, so $\rho[W\cup S]\ge3w-1$ by \eqref{eq:wt-loss}.
A last double on a run of length at least three is internal since
run ends come first. Restoring its ends gives $s\le6$ in (ii),
$s\le5$ in (i), the latter also for shorter runs. Comparing with
$U_6(u),U_5(u)$ respectively gives $w\le5$. Opposite the source,
five main and at least five ordinary points leave no room for a
double, yet eight main units need eight distinct neighbours.
On the source side $w\ge3$ since one neighbour escapes the cut.
Keeping the pair edge and centring further stars inside gives
at least $3w$ edges with connected cover $W$, against
\eqref{eq:pairs}.

At six $w\le17$ since eighteen points need weight $55$ against
$34+18+1$ contained or crossing. Thus \eqref{eq:wt-loss} applies
to nonempty $Y$. In (i), now with $r\le3$, $n\ge25$ and the
bounds on complements of orders twelve and thirteen give
$\rho(Y)\ge3t+\mathbf1_{\{t\le11\}}$ for $t>0$.

At five with $r=0$ outside the deletion test, $x\le6$ since
seven ordinary points cost at least $22$. Stars centred in $X$
give $3x+1\le U_5(x)+2x$, impossible. For $r>0$ at most one
group is cut, none for $r\ge3$. Initially there are $k-1-r$
places for $5-k$ groups, at insertion $d-r$ places with at most
$4-d$ groups costing one and others two. Two losses require a
cut group and its opposite corner, so $\ell\le\min\{2,x\}$.
At six two losses require opposite cut groups, whose links
match members. Thus $\ell$ is at most the number of cut groups.

Consider (i) and initial tests at six. No group is cut initially
at $k=0$ or in the deletion test. For $r\le1$,
\eqref{eq:common} gives $L_g(j)\le\min\{j+1,4\}$, impossible
even allowing one extra unit at five for $t\ge12$. Initially at
six with $r\ge2$ at most one group is cut, so $\ell=0$.
Only $k=4$, $r=3$, $j=4$, $t=x=1$ remain, contrary to
Claim~\ref{cl:singleton}.

At five with $t\ge2$ we have $r=2,3$ and
$6\le L_5(j)+e\le6$. Thus $e=0$, $j\in\{4,5,10,13\}$,
and the retained graph attains $U_5(j)$. At $r=2$, $\ell=2$
and $j<13$ because of the cut group. Restoring the opposite
corner with its two edges gives $L_5(j+1)\le6$, forcing $j=4$.
After restoration, or directly for $r=3$, $j=5$, we have a
pentagon by girth, yet its five edges are covered by two points
of $Y$.

This leaves $r=3$, $j\ge10$. At insertion the source side has
$e\ge1$, the opposite side five main points besides the $j$.
Neither is possible. Initially $k=4$, $s=3$, $P\le9+4+3=16$.
Since $w\le10$, subtracting the opposite weight by
\eqref{eq:choice} gives $3u+1\le P+U_5(u)$, hence $u\le10$.
Yet $j<u$ since a main point represents or reaches a prescribed end.

Thus $t=x=1$ at five. Insertion would require $d+r$ main units
with distinct neighbours among $1+r$. Initially $k=4$ since
$r=2$ requires a cut group and $r=3$ three cut places.
At $r=2$, \eqref{eq:common} requires a double loss, so
Claim~\ref{cl:singleton} excludes both cases.

Only insertion at six remains. Suppose the small side is opposite
the source. It includes all six main points, so
$d+r\le i\le j\le14$. At most $d-r$ groups are cut, giving
by \eqref{eq:common}
\[
 \min\{j+1,8\}+e\le L_6(j)+e\le2r+\ell\le d+r\le j .
\]
Among $d-\max\{1,k\}$ old doubles at most $d-r$ are cut,
so $r-\max\{1,k\}\le e\le d+r-8$. Thus $d+k\ge8$ and $k\ge3$
since $d\le5$. Only the $k-b$ free main points supply two units
each. Hence $v=w-x\ge d+r-k+b\ge4$, whereas
\[
 |\partial_Q W|\le r+6+2m-v\le18-d-k-b\le9 .
\]
At least $39-20-9=10$ points lie beyond the boundary.
Since $k>0$ implies (iii), this contradicts Claim~\ref{cl:cut6}.

Thus $W$ contains the source and $w=t$. At most $5-d$ other
groups are unrequired, giving $3w+1\le34+2+3(5-d)$, hence
$w+d\le16$. The source pair and its five neighbours give
$7\le j=w+r\le16$. Since $e\ge1$,
\[
 8\le L_6(j)\le2r+\ell-1\le r+d-1.
\]
At $r=4$ at most one group is cut, so $\ell=0$.
Hence $r=d=5$, and all marks are doubles by the choice of $t_0$
at $k=0$.

Now $w=x+2\le11$. Restoring both main ends of the source mark
gives boundary size at most ten since another main point was
never omitted. Lemmas~\ref{lem:tree-block} and~\ref{lem:sides6}
give $w\le4$ by connectivity of $W$. The source double adds one
in \eqref{eq:diam}. No group is cut and each ordinary point sees
at most one main point, so $2w+3\le5+2+x$, forcing $x=0$.
By Lemma~\ref{lem:mincomp} the missing group $q$ has precisely
one neighbour in each open gap.

Select the prescribed edge $xy$ for a sole double, otherwise
a free double group $p$ maximizing its omitted main ends.
At $k=0,1$ both are omitted since at least three marks are
internal. Let $L,R$ flank this requirement among the contacts
and $P$ be the $L,R$ arc avoiding it. Withhold the three other
contacts. Seek three further paths from $p$, or from $x,y$
using both sources, disjoint except at sources, first reaching
$P\cup\{q\}$ at distinct targets including $L,R$. For $p$
also target its omitted main ends. Reaching one inserts $p$ by
changing its passage after replacing the omitted arc by $LqR$.

Use unit vertex capacities except at sources. Augment the old
arms to $L,R$ by integral flow with absorbing targets. Augmentation
preserves previous source outflows and target inflows as lower
bounds. Otherwise max-flow min-cut gives two nonsource blockers,
one per old arm, both ordinary since other special points are
omitted or targets. For $p$ these and the withheld contacts
give the preceding cut with $r=d=5$, interchanging $p,q$ on
the new rim $P+LqR$. Our choice of $p$ preserves the boundary
bound. Thus $p$ sees all three withheld contacts, contrary to
the matching of links with $q$.

For two sources write $xabcdy$ for the remaining main path.
Cut the blockers, withheld contacts, both members of $q$ and
$a,d$. This separates $x,y$ from $b,c$ in $Q$, leaving $b,c$
at least two further neighbours since only blockers can remove
any of their four. By Claim~\ref{cl:cut6} the component $D$ of $x,y$
has order two or three. No point there sees a withheld contact,
else members of the double are linked in at most three further
steps. Since $Q[D]$ has diameter at most two and meets the
double, \eqref{eq:diam} gives
$6\ge|\partial_Q D|\ge2|D|+3\ge7$, a contradiction.

Thus we have three arms. The third end $t$ cannot be $q$, whose
neighbours are withheld or absorbing. Choose a contact $F$ in a
closed gap with $t$ on $P$. For two sources with both $L,R$ arms
from $x$, join $L,R$ via $x$ and replace the $t,F$ arc by the
arm to $y$ followed by $yqF$. Otherwise orient $P$ so $L,t$
use $x$ and $R$ uses $y$, writing $x=y=p$ for one source.
Retain the outer arcs. In order $L,F,t,R$ join $L,t$ via $x$
and $F,R$ via $q$ or $qy$ for one or two sources respectively.
In order $L,t,F,R$ join $t,R$ via $xy$ (just $p$ for one
source) and $L,F$ via $q$. This allows $F$ at either end of
$P$ and always gives the required cycle, a contradiction.
\end{claimproof}

\Needspace{5\baselineskip}
\begin{claim}\label{cl:onemark}
In a system minimal for $(N,c)=(14,18)$ or $(21,26)$ with Berge
girth at least $g=5$ or $6$, respectively, no Berge $g$-cycle
contains an ordinary edge.
\end{claim}
\begin{claimproof}
Suppose otherwise. If a mixed $g$-cycle occurs,
Claims~\ref{cl:cut6} and~\ref{cl:cuts}(i),(iii) give $g=6$,
$n\ge39$ and just one mark per mixed hexagon. Thus Claim~\ref{cl:hidden}(ii)
applies. Otherwise (i) applies. In its notation we reduce both
cases to four independent edges.

In (i) a shortest cycle through all terminals lifts, since three
edges of a double would be consecutive with a bypassable
nonterminal. By $\rho(V(C))\ge3g+1$ the terminals meet at least
$2g+1$ further units. Delete some $x$ with $d_H(x)\ge3$,
at six also its opposite $y$ and, if $d_H(y)=2$, both further
neighbours $a,b$ of $y$. Write $D$ for the deleted set.
Covering the remaining four terminals suffices. Claim~\ref{cl:hidden}
restores $y$ at six with $X=\{x\}$, then $x$ with $X=\varnothing$.
In $H$ these four terminals and their neighbours neither meet nor
see $D$, since a three-edge path to $y$ from a terminal could
start only at $x$.

In (ii) fix the mark $B$ of weight $h$, perform the triple
replacements once and consider all hexagons through $B$ with
originally ordinary path $xabcdy$, taking $d_H(x)\ge d_H(y)$.
A shortest cycle through the terminals and prescribed edge in
$\widehat H$ lifts by activating any missing triple group, or
contradicts Claim~\ref{cl:cuts}(iii) for a double.

Choose such a hexagon with $d_H(w)\ge3$ at some terminal $w$
if possible. Otherwise every such terminal has further degree
two and we take $w=c$. Delete $w$ and, only in this latter
case, both further neighbours. Write $R$ for the deleted
neighbours. Their edges to $w$ are ordinary by \eqref{eq:wt-loss}.
Again Claim~\ref{cl:hidden} leaves four requirements.

An ordinary point outside $R$ seeing both $R$ and a special point
is \emph{affected}. It lies on an originally ordinary three-edge
path from $w=c$ to $x$ or a member of $P$ by the three-edge
restriction. Closing via $B$ and $ydc$ makes both internal points
terminals of another such hexagon, hence of degree four.
If $R\ne\varnothing$ and all $i=d_H(x)\le2$ neighbours of $x$
are affected, the resulting $c,x$ paths are internally disjoint
by girth. Adding their interiors to the six main points gives
a set $U$ with
\[
 19+6i\le\rho(U)\le5+h+8+2i+i(8-3)\le16+7i,
\]
subtracting each path's three repeated edges. This forces $i\ge3$.
No neighbour of $y$ is affected and $d_H(q)\ge3|P|+1-h\ge3$.

Remaining special points retain their further neighbours. Replace remaining terminals of degree two or three
by cliques on their neighbours with one prescribed edge each,
splitting the rest into matched twins. In (ii) contract ends
of $xy$ or $xq$ of further degree below three to unaffected
neighbours. A cycle through this matching suffices.

Suppose at most three vertices separate two surviving matching
ends. Restore terminals with surviving twins or clique neighbours,
cutting those with both twins cut. A terminal losing all neighbours
stands alone. Restore contracted ends with their representatives
or, if these are cut, their sole remaining neighbour if any.
Restore $P$ with $q$, placing unforced points arbitrarily,
including $y$ after reversal. Add $D$ or $\{w\}\cup R$ to the cut.

In (i) only $8-g$ edges of $C$ can cross. Since
$3(|D|+3)+8-g\le c+1$, \eqref{eq:cutprinciple} gives a side
of order below $N$. Take a restored component $W$ there containing
a surviving prescribed end, hence a terminal and its neighbour
by restoration or degree. With $t$ terminals, $C$ adds at most
$\min\{2t,4-t\}\le2$ boundary points. Thus
$|\partial_Q W|\le3+|D|+2\le3g-9$, giving $d=|W|\le g-3$
by Claim~\ref{cl:cut6} since $n-N+1-(3g-9)>g-3$.
The terminal and neighbour miss $D$ in $H$. Each other point
sees at most two of $D$, since if $a,b$ were deleted,
$ya,yb$ are ordinary by \eqref{eq:wt-loss}, so no survivor sees
$y$ or both $a,b$. Thus \eqref{eq:diam} gives
$2d+2\le|\partial_Q W|\le3+2+2(d-2)=2d+1$.

In (ii) the cut has size at most $3+1+1+|R|\le7$, allowing
one extra if $q$ is cut. Only three displayed ordinary edges and
$B$ can cross. Since $3\cdot7+3+h\le27$, \eqref{eq:cutprinciple}
gives a side of order below twenty-one with interior $W$.

Some prescribed position $z$ in $W$ has an ordinary neighbour
$p$ there. Take a surviving clique end, neighbour of a surviving
twin (by degree), or surviving contracted representative as $p$.
If an uncontracted end loses all neighbours, three ordinary points
are cut and its mate survives with disjoint neighbourhood.

For subsets of $W$ with boundary at most nine, at least
$39-20-9=10$ points lie beyond it. Thus $W$ has at most three
special points, else $|\partial_Q W|\le3+2+8-4=9$, against
Claim~\ref{cl:cut6}. Its ordinary points $X$ miss $w$ in $H$
if $R\ne\varnothing$. Allowing one extra for $q$ gives
$|\partial_Q X|\le4+2+3=9$, so $|X|\le3$ by the same claim.

Each point of $X$ sees at most one special point and one of $R$.
Affected points have distance at least three through ordinary
points by girth via $B$. Thus connected $X$ has at most one
affected point, giving by \eqref{eq:diam}
$2|X|+2\le|\partial_Q X|\le3+|X|+1$.
A disconnected triple needs nine neighbours against $3+3+2=8$.
A disconnected pair needs seven, forcing two affected points
sharing a cut neighbour. Hence $X$ is a singleton or adjacent pair.

For $X=\{p\}$ with $p$ affected, $z$ is $x$ or $q$ and
uncontracted. Each of $p,z$ needs two ordinary cut neighbours,
all distinct by girth since $pz$ is ordinary, even changing
spares via $B$. This is impossible.

Otherwise a pair attains the boundary bound and an unaffected
singleton needs four neighbours. Thus all three cut points see
$X$. In a pair exactly one point is affected and both see
special points, since two distinct neighbours in $R$ would close
a short cycle. By \eqref{eq:diam} the pair meets weight seven.
Its affected point has four ordinary edges, so the other also
meets weight four. In either case equality and star replacement
make $zp$ ordinary. Any other further neighbour of $z$ closes
a cycle in at most five steps through $X$, even changing spares
via $B$.

Thus $z$ was contracted and $p$ unaffected. A second point of
$X$ would be affected, closing a short cycle via $B$, so
$X=\{p\}$. All three cut points are ordinary. The mate of $z$
survives inside or was contracted to a cut point, hence sees $p$
or a cut neighbour of $p$, impossible via $B$.
Lemma~\ref{lem:fourprescribed} now gives the cycle in either case.
\end{claimproof}

We turn to Berge cycles of lengths seven and eight. Let $b$ and $j$ count
doubles and marked runs, respectively. Take
\[
\begin{array}{c|cc|cc}
g&N&c&N^*&c^*\\ \hline
7&33&42&33&45\\
8&36&51&40&57
\end{array}
\]
with the starred parameters used only when every Berge $g$-cycle
has at least three doubles. We omit stars in common estimates.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Claims 18\textendash 19. Berge cycles of lengths seven and eight}{groupbound78}
\begin{claim}\label{cl:bound78}
Under \eqref{eq:choice} at Berge girth at least $g$, we have $n\ge2N$.
Suppose $Q[D]$ is connected, $1\le x=|D|\le n-N$ and
$H=|\partial_Q D|\le c/3$. Let $\beta$ count objects of types $A,B$
meeting $D$.
\begin{enumerate}
\item[{\rm(i)}] If $x=g-1$ and $Q[D]$ is not a path, then
$H\ge2g+\beta$, with an incidence tree at $H=2g$.
\item[{\rm(ii)}] For $H\le14,17$ at $g=7,8$, respectively, $x<g$
unless $g=x=8$, $H=17$ and $\beta=0$. Then the replacement in
Lemma~\ref{lem:tree-block} induces on $D$ an eight-cycle or a tree
of diameter at least six.
\item[{\rm(iii)}] With starred parameters $x\le7,9$, respectively.
Equality requires a path with $H=15$ at seven and radius at least
four in $Q[D]$ at eight.
\end{enumerate}
\end{claim}
\begin{claimproof}
To prove $n\ge2N$ apply tree replacement and the endpoint test
$M_i(6-2(c-a)/n)>n$ on $[N,2N-1]$. Take $(i,a)=(g,0)$ initially,
and with stars $(g,3)$ if three doubles exist, $(g+1,0)$ otherwise.

Pad the boundary to $S$ of size $L=c/3$. Then $x+L<N$, else
\eqref{eq:wt-loss} and \eqref{eq:choice} give
$3x+1\le\rho(D)\le\rho[D\cup S]\le3x-1$.
Lemma~\ref{lem:tree-block} gives $J$ on $D\cup S$ with
$m=3x+1+h$ edges, $h\ge\beta$. At $x=g-1$, $J[D]$ is a tree.
A shared outside neighbour gives a $g$-cycle through $D$ projecting
to a shortest Berge cycle, whence $Q[D]$ is a path. Otherwise
$m=x-1+H$, proving (i).

Even for $p$ components of $Q[D]$, summing \eqref{eq:wt-loss} gives
$m\ge3x+p+\beta$, so $E=m+e(J[D])-4x\ge\beta$ in
Lemma~\ref{lem:distance-three}. At seven this excludes
$10\le x\le32-L$. For $L=14$ the left side of
\eqref{eq:distance-three} is negative through $17$, and
$M_7(110/32)>32$ at $18$. For $L=15$ it is at most $27$, so
$\beta\le2$ and $J$ has girth at least eight. Hence $q_v\ge3$
at degree four, giving $11E+\sum q_v\ge3x>27$.
At eight with $L=17$, $14\le x\le18$ gives $q_v\ge x/3$ at
degree four by integrality, contradicting $2x^2/3-24x+204<0$.

For connected $D$, positive $t$ in \eqref{eq:prune} contradicts
$P_g(1+2t/w)\le w$ by the endpoint test at the listed values.
Use row two for $L=15$, $h=0$, since no double meets $D$.
\[
\begin{array}{ccllc}
g&L&\text{Range}&\text{Lower bound on }t&w\\ \hline
7&14,15&x\le9,\ L-h\le14&\max\{1,(2w-15)/3,w-10\}&9,15,24\\
8&15,17&x\le13&\max\{1,(2w-18)/3,w-14\}&21/2,24,30\\
8&19&h\ge8&\max\{1,(2w-12)/3,2w-48\}&15/2,33,39
\end{array}
\]
In rows one and two, $x\ge g$ forces $2x+1+h-L=t=h=0$,
so $(g,x,L)=(7,7,15)$ or $(8,8,17)$. No isolated point was
pruned. Since $w\le x+1$, $J[D]$ is a cycle or a tree with two
points at distance at least $g-2$ sharing a neighbour in $S$.
Local girth eight forces a path at seven.

Let $L=19$, $9\le x\le20$. The $b$ incident doubles satisfy
$b\le7$ by row three and $t\ge2x-18+b$. Replace $a=(b-2)_+$
double trees by stars with new centres. An eight-cycle would
avoid these centres by projection yet use three doubles.
Pruning $S$ is unchanged, so the new order $w\le44$ satisfies
$w\le x+t+1+a$. Thus $3t\ge2w-20-(2a-b)$ with
$2a-b\le\min\{t,3\}$. Positive $t$ gives
$t\ge\max\{1,(w-10)/2,(2w-23)/3\}$, contradicting Moore at
girth nine at $12,16,44$. Hence $t=b=0$, $x=9$. At local girth
nine, radius at most three gives $H\ge20$ by \eqref{eq:diam}.
For (ii) with stars reapply rows one and two padding to $14,17$.
\end{claimproof}

\Needspace{5\baselineskip}
\begin{claim}\label{cl:initial78}
Under the hypotheses of Claim~\ref{cl:bound78} without stars, if the
expansion has no nested pair, each Berge $g$-cycle with $m$ marks
and $b$ doubles satisfies
\begin{equation}\label{eq:allowed78}
 m\le g-5,\qquad\text{or}\qquad m=g-4,\ b\ge3,\qquad
 \text{or}\qquad g=8,\ m=b=5.
\end{equation}
\end{claim}
\begin{claimproof}
Otherwise $k=g-m\le4$. Since $n\ge2N$ and special neighbourhoods
are disjoint, Claim~\ref{cl:smallcutcost} and \eqref{eq:common}
give a small side with $L_g(j)+e\le2r$ for each failed test, here $j=t+r$.
For $1\le j<N$,
\[
 L_g(j)\ge\min\{j+1,(j+2g-5)/2,2g-3\}.
\]
Otherwise integrality gives
$U_g(j)\ge\max\{j+1,(3j-2g+8)/2,2j-2g+5\}$, contradicting
Moore by monotonicity through $2g-6$ and the endpoint test at
$2g-6,2g-2,N-1$. Initially $j\ge r+1$, $L_g(j)\le2r\le6$,
so $j\le5$. Now $L_g(j)\ge j+2$ by acyclicity, leaving only
$k=4$, $r=3$, $t=x=1$, excluded by Claim~\ref{cl:singleton}.

At insertion, $d-k'$ of the $d\le g-1$ requirements are free
doubles, where $k'=\max\{1,k\}$. Then $d+k'\le9$ since
$d\le k+b-1$ for $k=3,4$. Consider cuts of cost at most $d$
separating the next double $q$ from the rim. Each gap contains at least
two ordinary points. For $d\ge5$ we may restrict the targets to the
requirements and $2d-2$ ordinary points, even after exchanging $q$
with a free double, since $P\le6g-1$ in Claim~\ref{cl:smallcutcost}
uses only cost and requirements.

On a small target side $e\ge r-k'$ and $j\ge2r$. Indeed the
full rim gives $j\ge2d$, and reduced targets give $j\ge2d-2+2e$,
where $r=d$ implies $e\ge d-k'\ge1$. Since $k'\le4$ and
$r+k'\le9$, this gives
\[
 \min\{2r,r+k'\}\ge L_g(j)\ge
 \min\{2r+1,r+9/2,11\}>\min\{2r,r+k'\},
\]
a contradiction.

Keep the pair edge of $q$ on the small source side, deleting other
special points. Unless isolated, $q$ sees one of the $x$ ordinary
points in its component, which sees no other special point.
On $u=x+r+2<N$ points the stars and pair edge give
\[
 M\ge3(x+2)+1-2+1-(x-1)=2x+7
\]
edges. Hence $L_g(u)\le2r-2$, forcing $u<2r$ by the bound above
since $r\le g-1$. Thus $x\le r-3\le g-4$. The $x+2$ points
induce a tree of diameter at most $g-3$ without shared outside
neighbours. Hence $2x+7\le x+1+r$, forcing $g=8$, $r=d=7$,
$x=1$, with sole ordinary point $z$.

If insertion fails take the rim of Lemma~\ref{lem:mincomp}.
Since neither $q$ nor $z$ sees another special point, contacts
lie in distinct open gaps. As $d_H(q)\ge5$ by \eqref{eq:wt-loss},
five see $q$ directly, or four do and all seven gaps have contacts.

Choose five contacts, at most one indirect, with $L,R$ flanking
a free double $p$ and the other three missing $p$. Any five direct
contacts work since $2(d-5)<d-k'$ bounds the choices excluded by
missed gaps. With four direct contacts choose $p$ next to one,
adding the contact in its other gap if indirect, otherwise any
indirect contact missing $p$. At most one neighbour of $z$ sees
$p$ by girth.

On the $L,R$-arc $P$ avoiding $p$, withhold the other three contacts.
Augment the arms from $p$ to $L,R$ to $d-2$ arms ending on $P$ or
at $q,z$, preserving $L,R$. Give free requirements capacity two,
other points one and $p,q,z$ unlimited capacity, ignoring $z$ if
absent. Failure gives blockers
of cost at most $d-3$. Adding the withheld contacts restores the
cut with $p,q$ interchanged since $P$ contains at least $2(d-2)+2$
ordinary points. Only blockers can see $p$, too few for isolation.
The exception requires all seven contacts, yet two withheld direct
contacts cannot both see the companion of $p$ by girth through $q$.

An extra arm to $q$ or $z$ closes $P$ through $p,q$, using a direct
contact at one end and the arm to the other. If an extra end $w$
shares a closed gap with a selected contact $v$, orient $P$ in
order $L,v,w,R$. Keep the outer arcs, joining $v,R$ through $q$
and $w,L$ through $p$, allowing $v=L$ and using $z$ at most once.
Otherwise $d-4$ extra ends occupy $d-5$ gaps. Counting a repeated
free end in both adjacent gaps gives two distinct ends sharing a gap.
Join these through $p$ and close $P$ through $q$.
\end{claimproof}

Suppose Claim~\ref{cl:active78} below fails. Choose a Berge $g$-cycle
minimizing $b$. If $m>g-5$, every Berge $g$-cycle has at least
three doubles by \eqref{eq:allowed78}. Pass then to a minimal
subsystem for $(N^*,c^*)$ and minimize $b$ again, possible since
$n\ge2N^*$ by Claim~\ref{cl:bound78}. The same Moore tests at
order $N$ permit star replacements on further triples. Projection
preserves $b$ without decreasing $m$, so \eqref{eq:allowed78}
and Claim~\ref{cl:bound78} persist.

Number main points modulo $g$, object $i$ containing $i,i+1$.
Compress the $j$ marked runs. Each end needing reversal meets,
with its two spares, weight at least ten, only four displayed.
Use a spare of further weight at least three, collecting the old
ends in $Z_0$. Match compressed path ends and split each free main
point and each identified spare pair of a double into matched roots. Retain
the further cliques on ordinary points and roots. A shortest cycle
through this matching of $g-m+b$ edges lifts as before
Claim~\ref{cl:smallcutcost}.

Every optimal end has an unused neighbour. A used neighbour has
number one by Lemma~\ref{lem:slots}, hence follows the mate at a
split position by disjoint neighbourhoods. Such positions have
degree at least two.

Let $P$ denote the special points and $I$ the positions of $A'$
in Lemma~\ref{lem:trap}, restoring identified pairs. Put
\[
 A=(R^*\setminus A')\cup I\cup Z_0,\qquad
 S=B'\cup\bigl(P\setminus(I\cup Z_0)\bigr),\qquad Y=Y'.
\]
Reachability and the choice of $Z_0$ exclude objects meeting both
interiors. Put $h=2g-1+m-j$ and let $\eta$ indicate a fixed split
main point. Only split main points increase $|A'|-|I|$, and the
fixed edge is unreachable. Hence
\begin{equation}\label{eq:separator78}
 |S|\le g+2m+|A'|-1-|I|-|Z_0|\le h-\eta-|Z_0|.
\end{equation}
Since $3h\le c$ by \eqref{eq:allowed78}, \eqref{eq:cutprinciple}
gives a side of order below $N$ whenever $Y\ne\varnothing$.

Take initial and final ends on different paths if possible. With
the final end fixed let $\mathcal V$ be the \emph{available}
initial positions attainable by equality moves in Lemma~\ref{lem:slots}.
For $v\in\mathcal V$ choose a component.

If possible take $|A\cup S|<N$ (case A), using the corresponding
free and fixed ends. Extension, rotation and trimming put
$\mathcal V$ and adjacent unused components in $A$.
Take the component of $v$ in $Q[A]$.

Otherwise, in case Y, allow any orientation. Fixing $v$ in
Lemma~\ref{lem:trap} puts adjacent unused components in $Y$, so
$|Y\cup S|<N$. Adjoin $v$ to $Y$, restoring identified spares,
and take its component. Only at a main point on a double omit $v$,
taking the component of its unused neighbours in the first object.

By \eqref{eq:separator78} the boundary has size at most $h-\eta-|Z_0|$ in A and $h$ in Y.
In Y removing a split position from $S$ together with $\eta$ covers
two main neighbours. At a run end the next point is internal or
the fixed mate, allowing $|Z_0|$ for reversals. Restoring a reversing
spare adds at most its old end, retaining that saving.

Start from $v$ through all further objects at a spare (both if
identified) or one further object $F$ with an unused neighbour
at a main point. Continue at unused points through all objects
except the parent. Through depth $d$ (in objects) count
unused points $u_d$, used nonroots or \emph{contacts} $c_d$ and
special points $\lambda_d$, excluding $v$ and used first neighbours.
Write $q=u_1$, with initial weight $q+z$. Thus $z\le0$ except
possibly $z=1$ at split positions with $q\ge2$.
Until a collision, with $e_d$ counting objects of types $A,B$
at levels $2,\ldots,d$,
\begin{equation}\label{eq:growth}
 u_d+c_d+\lambda_d\ge3u_{d-1}+1-z+e_d\qquad(d\ge2).
\end{equation}
Apply \eqref{eq:wt-loss} to the $u_{d-1}$ unused points. Level one
gives $z$ fewer children than its weight, later levels $e_d$ more.

For a contact at depth $d$ supplied as number $i$ by $w$, with
$\Delta$ denoting displayed distance,
\begin{equation}\label{eq:distance}
 i\le d,\qquad \Delta(v,w)+i+d\ge g.
\end{equation}
Apply Lemma~\ref{lem:slots} and close the internally disjoint
unused and used routes along a shortest displayed arc, shortening
repeated objects. Equality makes $w$ available in the first bound
and gives a Berge $g$-cycle in the second. Girth excludes returns
to $v$, even between identified spares at depth two.

For two contacts on one segment, add their number difference to
their distance through the growth, allowing one step between
identified spares. A sum below $g$ forces both routes into one
object by incidence girth. Thus the contacts have equal depth and
consecutive numbers, since longer intervals admit shortcuts.

Assign each supplying segment its main supplier or old end after
reversal. For a spare pair use the forward end of its double,
orienting each run away from its supplying end or arbitrarily
if neither supplies. Each matching edge supplies at most once,
so assignments are distinct. Place spares midway on their objects.
A segment supplying at least $r$ contacts through depth $d$ supplies
some $i\le d+1-r$. Its assignment has circular distance at least
$\Delta(v,w)-3/2\ge g-2d+r-5/2$ from $v$, losing at most one at $w$
and half at $v$. Counting integers on the opposite arc gives at most
$B_{d,r}=(4d+6-2r-g)_+$ such segments.
If all available positions are main, a spare cannot supply number
$d$ through depth $d$, so its least number is at most $d-r$.
Either supplier now gives distance at least $g-2d+r-1$ and bound
$R_{d,r}=(4d+3-2r-g)_+$.

Put $L=1+u_3$, $s=c_2$, $\lambda=\lambda_3$, $D=u_2+s-4$.
Let $\ell$ count supplying segments through depth three and $b_2$
doubles at depth two.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Claims 20\textendash 21. Rotating paths}{groupmain78}
\begin{claim}\label{cl:main78}
Every available position is main and every choice of $F$ gives
$q=1$. Moreover $s+\lambda\le9-g$, $D\ge b_2$ and
\begin{equation}\label{eq:short78}
 \ell+L+\lambda\ge14-3s+\max\{D,\,3D+b_2+s-R_{3,2}\}.
\end{equation}
\end{claim}
\begin{claimproof}
Grow two levels from an available spare of object zero.
Girth excludes collisions and special arrivals. At most $9-g$
contacts have number one. At seven only point $4$ and spares on
$3,4$ qualify, and marking both makes $4$ internal. At eight only
a spare on $4$ qualifies.

An identified pair meets further weight at least five by
\eqref{eq:wt-loss}, so $q\ge4$, $u_2+c_2\ge3q\ge12$.
At most $B_{2,1}=12-g$ segments supply number two. Including
the pair leaves at least $14-(9-g)-(12-g)=2g-7$ points.
Their diameter at most five and radius at most three contradict
Claim~\ref{cl:bound78}.

At a reversing spare $q\ge3$, $z\le0$, so $u_2+c_2\ge10$.
No identified pair supplies number two by availability. By
\eqref{eq:distance} each number two supplier represents a main
point or run meeting $\{3,4,5\}$ at seven or $\{4,5\}$ at eight.
Including the spare leaves at least $11-(9-g)-(10-g)=2g-8$ points.
The reversal gives boundary at most $h-|Z_0|\le4g-15$ by
\eqref{eq:allowed78}. Claim~\ref{cl:bound78} bounds the order
by $2g-8$. Thus the component has radius at most two, forcing
boundary at least $4g-14$ by \eqref{eq:diam}.

Grow three levels through $F$ at a main point. Girth excludes
collisions. Special arrivals require $g=7$ and an opposite spare
at depth three. Two such routes through $F$ close in at most six
steps, as does one with a depth two contact supplied by that object.
By \eqref{eq:growth},
\begin{equation}\label{eq:level-three}
 u_2\ge3q+1-z-s,\qquad c_3\ge3u_2+2+e_3-z-L-\lambda .
\end{equation}
A segment supplies at most twice, then only at depth three.
Indeed routes between contacts have length at most five, so
consecutive numbers share one branching object at equal depth
and three give a shortcut. A difference of two needs a main
supplier for number three, excluding number one at depth two by
\eqref{eq:distance}. Even this difference is impossible at eight
or for $q=1$, with route length at most five or four respectively.

Number two at depth two needs a main supplier at distance at least
$g-4$. At seven a special arrival or number one at depth two merges
the opposite points into one run. Hence $s+\lambda\le9-g$.
Assignments for segments supplying twice or at depth two have
distance at least $g-5$, giving at most $R_{3,2}=11-g$ such segments.

Let $\alpha$ indicate a split initial position. Then
$L\le2g-7-\alpha$ by Claim~\ref{cl:bound78}, since split positions
are retained and the growth has diameter at most five and radius
at most three about $v$ or a first point. At seven at most
$6-\alpha$ edges supply, excluding the final and any split initial
edge. At eight use $R_{3,1}=5$. Adding $11-g-s$ possible repeats
gives $c_3\le24-2g-(8-g)\alpha-s$. Thus for $q\ge2$,
\eqref{eq:level-three}, $s+\lambda\le9-g$ and $z\le\alpha$ give
\[
 6\le9q-12\le2s+\lambda+4z-(9-g)\alpha\le13-g.
\]
Equality forces $g=7$, $q=s=2$, $\lambda=0$, $z=\alpha=1$,
so $F$ is a triple. Also $L=6$ and seven matching edges are
needed, so all marks are doubles. The triangle at $v$ forces
$h\ge14$ by Claim~\ref{cl:bound78}(i), hence $b\ge2$.
Either depth two contact closes a shortest cycle using the triple,
contrary to minimality of $b$ and \eqref{eq:allowed78}.

Thus $q=1$, $z=0$, and no further double meets an available point
since at most one neighbour is used. As $F$ has weight one,
for the first unused point $a$ and its unused children $X$,
\[
 D=|X|+s-3=\rho(\{a\})-4+e_2\ge b_2 .
\]
Substitute $u_2=4+D-s$, $e_3\ge b_2$, $c_3-\ell\le R_{3,2}-s$
in \eqref{eq:level-three} for the second bound in \eqref{eq:short78}.

For the first, merge contacts of each segment. Repeats lie in
one object, so only triples can give fewer children than their
weight. Each $x\in X$ retains at least two children, three if its
parent object has weight one. Indeed a triple gives at least two
and cannot stand alone after such a parent since $x$ then meets
weight at least five. At most $D$ parent objects have weight above
one. Doubles count in $e_2$, and $k\ge1$ triples at $a$ give
$\rho(\{a\})\ge\max\{5,1+3k\}\ge4+k$. At most $3D$ children
have such a parent, giving
\[
 \ell+L+\lambda\ge5+D+3|X|-3D=14-3s+D.
\]
\end{claimproof}

Label $v$ zero. A main supplier $w$ at depth two supplies number
two. For segment prefix $wxy$, rotate at $y$ and trim to $w$,
freeing $x$. Now $wxy$ gives the \emph{reverse contact} on $vay$
with unchanged final end. Each shortest displayed $v,w$-arc closes
a Berge $g$-cycle. Only the second object of either route can be
a further double.

Put $r=m-j$, so $h=2g-1+r$. Write $f$ for the final edge.
In Y choose it on a run if possible over all optimal families,
preferring a run with a nondouble. Let $t$ indicate omission of zero. The
component of order $x$ and boundary size $H$ contains $L-t$ points
within two steps of $a$, at most five on a path. If $x=L-t$,
\eqref{eq:diam} gives $H\ge2x+2$ plus the number of incident doubles.
An internal run point in $S$ touching it then neighbours a retained
zero or has displayed distance at least $g-4$ from zero, since
further routes through the growth have length at most four.
Deduct untouched points from the boundary bound.

\Needspace{5\baselineskip}
\begin{claim}\label{cl:active78}
Under the hypotheses of Claim~\ref{cl:initial78}, some induced
subsystem has Berge girth at least $g+1$, order at least $2N$
and deficit at most $c^*$.
\end{claim}
\begin{claimproof}
Let $g=7$, $\tau=m-b$. By \eqref{eq:allowed78}, $m\le2$ or
$m=b=3$. Excluding $f$ gives $\ell\le6-\tau$. Deduct one more
at a free point or at a double end unless its spare is final,
since that spare cannot supply from distance one. Thus in Y with
$b>0$, $\ell\le5-\tau$, as our choice of $f$ leaves only free
points and double ends initial.

Even omitting zero gives $L\le6$. Otherwise six reached points
fill a nonpath component by Claim~\ref{cl:bound78}, necessarily
omitting zero. Deduct the next two run points, stopping at the
run end if earlier. They are internal or the fixed mate, reversals
covered by $|Z_0|$. Thus $H\le13$ since a singleton run gives
$r\le1$, contrary to \eqref{eq:diam}. With zero retained, $L=6$
requires $H\ge14$ plus the number of incident doubles.

By \eqref{eq:short78}, $s\ge1$ since $\ell+L+\lambda\le13$.
A special arrival or depth two spare contact joins $a$ to a spare
on $3$ in two steps. A concurrent depth two main contact joins $a$
to $3$ or $4$ in three steps, closing in at most six.
Thus $\lambda=0$, and $s=2$ requires $3,4$ supplying separately.

In A no small component contains the seven-cycle. In Y the final
end is main by Claim~\ref{cl:main78} with ends interchanged, and
unreachable. Thus $\mathcal V$ misses a main point. Since step
three generates the cycle, take zero in $\mathcal V$ with $3$ or
$4$ outside. Then $s=1$ as $s=2$ makes both available. Hence
$\ell+L\ge11$. If $b=0$, then $L\le5+r$ and
$\ell\le6-m-\mathbf1_{\{0\text{ free}\}}$, giving $\ell+L\le10$.

In A every supplier is reachable by rotation and trimming since
length may increase. Thus $|A|\ge L+\ell\ge11$. Pad its boundary
to $\max\{14,h\}$. The distance count \eqref{eq:distance-three}
in Claim~\ref{cl:bound78} excludes even disconnected $A$, since
$h=15$ requires three doubles on every seven-cycle.

In Y, $11\le\ell+L\le11-\tau$, so $m=b>0$. Whenever $s=1$,
\eqref{eq:short78} forces $\ell=5$, $L=6$, $D=0$. Thus $b\ge2$.
Indeed for $b=1$ the initial point is free since any available run
would be final. Then $H\le13$, impossible for $L=6$.

Each depth two main contact closes a seven-cycle using a further
double by minimality of $b$. If all $b$ lay on its three-edge displayed
arc, every run would meet an available endpoint,
excluding a final run. Both endpoints would then be free, leaving
only the middle edge for doubles.

Orient such a contact by reversal to put a double on its initial
route. Then $D>0$, so $s=2$ and \eqref{eq:short78} gives
$3D+b_2\le5$. Thus $b_2=D=1$. The other contact cannot use this
double, which would join the opposite points in at most five steps.
Its reverse route therefore uses a double. Rotating to that supplier
restores the initial situation. Repeating without backtracking moves
by three in the same direction, making all seven points available.

Hence only spares supply at depth two, $s=1$ throughout and
object $3$ is a double. At a free zero, $x=L=6$ requires $H\ge14$,
so an internal run point at $3$ or $4$ touches the component.
Its route to $a$ closes in at most $3+2+1$ steps with the two-step
route to a spare on $3$. Thus zero lies, say, on double $0$, and
$f$ is on a run. All five eligible edges supply, so each free
neighbour and any singleton run mate become available, supplying
only number three. Thus $6$ cannot be free. Since zero ends a run,
$5$ is a double, leaving $0$ a singleton. Its available mate $1$
forces a fourth double at $4$.

Let $g=8$, $R=\mathbf1_{\{r>0\}}$. Call $2,\ldots,6$ central.
Let $\xi$ count nondouble marks between consecutive central points
and $\zeta$ indicate that $f$ is a run edge or central free point.
We claim
\[
 L\le6+R+t,\qquad t\le\zeta,\qquad\ell\le5-\zeta-\xi .
\]
If $L-t\ge8$, a ninth point gives radius at most three, so
$x=8$ by Claim~\ref{cl:bound78} and $H\ge18$. Yet of the $r$
internal run points only the antipode and perhaps a run neighbour
of zero touch the component, giving $H\le15+r-(r-2)=17$.
For $r=0$, seven reached points would force a path by
Claim~\ref{cl:bound78}(i), also impossible.

Positive $t$ requires an optimal end on a run, hence a final run.
A run meeting $k>0$ central points contributes its edge and at most
$k-1$ spares, losing one per intervening nondouble since spare
suppliers need both ends central. A final run meets the central
points since any run missing them contains zero.

Thus \eqref{eq:short78} gives $14-3s\le\ell+L\le11+R$, forcing
$s=1$. A depth two double gives $D,b_2\ge1$ and
$\ell+L\ge11+3+1-2=13$. The unique contact at depth two comes
from the opposite main point, making it available. By reversal
both displayed halves close without further doubles. Thus $b=0$
by minimality and $t=0$. At opposite positions $\xi+\xi'=m$ and
$\zeta+\zeta'\ge1$ since $f$ cannot neighbour both. Adding
$11\le\ell+L\le11+R-\zeta-\xi$ in both orientations gives
$m+1\le2R$, impossible since $R=1$ requires $m\ge2$.
\end{claimproof}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Claim 22. Berge girth at least nine}{groupallnine}
\begin{claim}\label{cl:allnine}
Let a linear system of the four types above have Berge girth at
least $g\ge9$ and order $n\ge7g$. If its expansion has no nested
pair, then $\rho\le3n-9g$.
\end{claim}
\begin{claimproof}
Choose a counterexample minimizing $n$, then maximizing $g$.
Tree replacement gives $n\ge P_g(5-18g/n)\ge P_g(17/7)>9g$,
hence $n\ge P_g(3)>16g$. Both strict estimates hold at nine and
persist since $P_{g+1}(z)-P_g(z)=z^{\lfloor g/2\rfloor}$.
Thus the Berge girth is exactly $g$ and minimality gives
\eqref{eq:choice} for $(N,c)=(7g,9g-1)$.

Fix a shortest Berge cycle. The Moore test at $7g$ permits star
replacements. Use the preceding matching and partition $A,S,Y$.
If $m=g$, put $j=0$ and break at a double, guaranteed by
Claim~\ref{cl:letters}. A corner between a double and an $A$ needs
a further neighbour by \eqref{eq:wt-loss}, as does some corner on
a cycle of doubles. Break there if possible, otherwise between a
double and a triple, reversing the triple if necessary. Its end
and spares meet weight at least ten, at most five displayed, so
one spare has further weight at least three. We obtain one path
from the spare pair to the released end and $b-1$ split pairs.
A covering cycle lifts as before.

Put $s=2g-3$. Then $|S|\le2g-1+m-j\le3g-1$ and $|B'|\le s$.
Indeed for $k=g-m+b\ge2$ the fixed edge is unreachable, giving
$|B'|\le2k-3$ by Lemma~\ref{lem:trap}. For $k=1$ there are no
used nonroots. No object meets both interiors. By
\eqref{eq:cutprinciple} use the small A side if possible, otherwise
fix each available end in turn, putting adjacent unused components
in $Y$ and forcing $|Y\cup S|<7g$.

Suppose the ordinary points $X$ in the small interior number
$x\ge s$, with $p$ components in $Q[X]$. Lemma~\ref{lem:tree-block}
and \eqref{eq:wt-loss} on the components give at least $3x+p$ edges.
Deleting special points removes $y$ edges ending in an independent
set $E\subseteq X$ of order $y$. Indeed paths of length at most
three between special points close along at most
$\lfloor g/2\rfloor+1$ displayed objects, also excluding returns.

Pairs in $E$ sharing a neighbour form a matching. Otherwise
three points of $E$ lead to special points joined
in pairs by paths of lengths at most $4,4,6$ outside the display.
The special points are distinct since a return gives a cycle of
length at most six in the tree replacement. Their three intervening
arcs on the display therefore use at least $3g-14$ objects in total,
but at most $g+3$, counting an object twice at a spare. This gives
$2g\le17$.
Each pair shares at most one neighbour and each member of $E$
retains degree at least three. All ordinary boundary points lie
in $B'$, so $3y\le x+s-y+y/2$, giving $7y\le2(x+s)$.

Prune outside vertices of degree at most one, leaving $w$ vertices
and $w+t$ edges. Add $t\ge2x+p-s-y$ and $t\ge w-x-p$ as in
\eqref{eq:prune}. Since $w<7g\le21s/5$ and $x\ge\max\{s,w-s\}$,
\[
 1+\frac{2t}{w}\ge2+\frac{5x-9s}{7w}\ge
 \begin{cases}
  2-4s/(7w)&s\le w\le2s,\\
  19/7-2s/w&2s\le w\le21s/5 .
 \end{cases}
\]
At $s,2s,21s/5$ the bounds are $10/7,12/7,47/21$.
At nine their Moore bounds exceed $15,30,63$, respectively, with
$P_9(12/7)=30+44/2401$. The increments exceed $2,4,42/5$ by the
fourth powers. The endpoint test now gives $x<s$.

We show conversely that some available end reaches $s$ unused
points, all in the small interior. Use \eqref{eq:growth} and
$B_{d,r},R_{d,r}$, orienting a broken run from its released end.
Assign the break there if its spare pair supplies, since its mate
then cannot supply. Girth excludes collisions for $2d+1<g$
($2d<g$ from a main point) and special arrivals for
$d+\lfloor g/2\rfloor+1<g$.

For $g\ge15$ write $g=4a+3+r$, $0\le r\le3$. Since
$2a+\lfloor g/2\rfloor+1<g$, contacts first occur at depth
$a+1$ or later, with $c_{a+1}\le\sum_{i\ge1}B_{a+1,i}\le9-r$.
Iterating from $u_1\ge1$ ($u_1\ge2$ if $z=1$) gives
\[
 u_{a+1}\ge(3^{a+1}-1)/2-9+r\ge8a+3+2r=s
\]
by induction from $a=3$.

Let $9\le g\le14$. An available spare gives $u_2+c_2\ge10$,
at least $12$ if $z=1$, by the same further weights (three
unsplit, five split) as in Claim~\ref{cl:main78}.
By \eqref{eq:distance} only number two occurs
at depth two, supplied at ten by the opposite spare and at nine
by the opposite main point or a spare of an incident object.
If both are marked, the main point is internal or shares the break
edge. Thus $c_2\le(11-g)_+\le2$. Three consecutive numbers through
depth three give a shortcut as after \eqref{eq:distance}. A depth
two supplier cannot repeat since $2+3+1+1<g$, yet occupies a
possible repeat location. Hence $c_3+c_2\le B_{3,1}+B_{3,2}=30-2g$ and
\[
 u_3\ge31-3c_2-c_3\ge2g+1-2c_2\ge s.
\]

Thus all available positions are main and $c_2=0$. Only at nine can
an opposite spare occur at depth four. Two such routes share their
first object and close in at most $4+4-1+1=8$ steps, so
$\lambda_4\le1$. Put $H=R_{4,1}+R_{4,2}=29-s$.
If $u_1\ge2$, then $u_2\ge6$, $u_3\ge18-R_{3,1}-R_{3,2}\ge12$
and $c_4-H\le R_{4,3}+R_{4,4}\le6$, so $u_4+H\ge3u_3-7\ge29$.

For $u_1=1$ the first object has weight one and $z=0$.
Let $\ell\le R_{3,1}\le4$ segments supply through depth three.
Since repeats lie in one object, the first bound in
\eqref{eq:short78} with $c_2=\lambda_3=0$, $D\ge0$ gives
$u_3\ge13-\ell$. All routes share the first point. Three numbers
include two differing by two, impossible since $4+4-2+2<g$.
Nor can a segment supply both earlier and at depth four since
$3+4-2+3<g$. The $\ell$ earlier segments occupy $\ell$ of the
$R_{4,2}$ possible repeat locations but at most $R_{3,2}\le2$
can repeat. Thus $c_4\le H-\ell+R_{3,2}$.
By \eqref{eq:growth}, $u_4+H\ge39-2\ell-R_{3,2}\ge29$.
In either case $u_4\ge s$, a contradiction.
\end{claimproof}

\pdfbookmark[2]{Conclusion of the proof}{conclusion}
We now finish the proof of Theorem~\ref{thm:ces}. Starting with
the system in Claim~\ref{cl:proj}, choose successively a minimal
induced subsystem for each pair $(N,c)$ in the following table.
The last two columns give the bounds on the order and the deficit
at the end of each step. In the last two steps we include the further
restriction in Claim~\ref{cl:active78}.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cclccc@{}}
\toprule
$g$ & $(N,c)$ & Berge $g$-cycles excluded & Claims used & Order & Deficit\\
\midrule
5 & $(14,18)$ & Those with an ordinary edge & \ref{cl:cuts}(i), \ref{cl:onemark} & $\ge24$ & $\le18$\\
5 & $(17,24)$ & Fully marked cycles & \ref{cl:cuts}(ii) & $\ge33$ & $\le24$\\
6 & $(21,26)$ & Those with an ordinary edge & \ref{cl:cuts}(iii), \ref{cl:onemark} & $\ge33$ & $\le26$\\
6 & $(21,30)$ & Fully marked cycles & \ref{cl:cuts}(iv) & $\ge33$ & $\le30$\\
7 & $(33,42)$ & All cycles of length seven & \ref{cl:initial78}, \ref{cl:active78} & $\ge66$ & $\le45$\\
8 & $(36,51)$ & All cycles of length eight & \ref{cl:initial78}, \ref{cl:active78} & $\ge72$ & $\le57$\\
\bottomrule
\end{tabular}
\end{center}

For the first step, Lemma~\ref{lem:fiveorders} gives $n\ge24$.
By Claim~\ref{cl:onemark} every pentagon is fully marked.
Claim~\ref{cl:cuts}(ii)
excludes these as well. We now have Berge girth at least six.
If $17\le n\le32$, Lemma~\ref{lem:plane} and tree replacement give
$\rho\le U_6(n)\le3n-25$, a contradiction.

For the two steps at girth six we use Claim~\ref{cl:cut6}.
By Claim~\ref{cl:onemark} all hexagons surviving the third step
are fully marked. Any such hexagon in the fourth step contains a double
by Claim~\ref{cl:letters}. This gives $n\ge42$, and
Claim~\ref{cl:cuts}(iv) excludes such a hexagon.

Finally apply Claims~\ref{cl:initial78} and~\ref{cl:active78}
first at seven and then at eight. The order and deficit bounds
ensure at each step that the next choice is possible. The final
system has Berge girth at least nine and order $n'\ge72>7\cdot9$.
Writing $\rho'$ for its weight, Claim~\ref{cl:allnine} gives
\[
                      81\le 3n'-\rho'\le57 ,
\]
a contradiction. This proves Theorem~\ref{thm:ces}.\proofmark

\section*{Declaration of AI use}
The proof was obtained by GPT 6.3. The authors understand the main ideas and overall structure
of the proof and believe it to be correct. A detailed verification of the proof and a revision of its
exposition are currently underway.


\begin{thebibliography}{99}

\bibitem{AM}
N.~Afzaly and B.~D.~McKay,
\href{https://users.cecs.anu.edu.au/~bdm/data/extremal.html}{Extremal graphs and Tur\'an numbers},
Australian National University, tables for girth at least five and six,
accessed 23 December 2026.

\bibitem{AHL}
N.~Alon, S.~Hoory and N.~Linial, The Moore bound for irregular graphs,
\emph{Graphs Combin.} \textbf{18} (2002), 53--57.

\bibitem{BHKMS}
T.~B\"ohme, J.~Harant, M.~Kriesell, S.~Mohr and J.~M.~Schmidt,
\href{https://doi.org/10.1002/jgt.23012}{Rooted minors and locally spanning subgraphs},
\emph{J. Graph Theory} \textbf{105} (2024), 209--229.
Preprint at \href{https://arxiv.org/abs/2003.04011}{arXiv:2003.04011}.

\bibitem{Book}
B.~Bollob\'as, \emph{Extremal Graph Theory}, Academic Press, London, 1978.

\bibitem{B}
B.~Bollob\'as, Nested cycles in graphs, in \emph{Probl\`emes combinatoires
et th\'eorie des graphes} (Orsay, 1976), Colloq. Internat. CNRS
\textbf{260}, CNRS, Paris, 1978, 49--50.

\bibitem{CJMM}
D.~Chakraborti, O.~Janzer, A.~Methuku and R.~Montgomery,
\href{https://doi.org/10.1016/j.aim.2025.110228}{Edge-disjoint cycles with the same vertex set},
\emph{Adv. Math.} \textbf{469} (2025), Paper No.~110228.

\bibitem{CES}
G.~Chen, P.~Erd\H{o}s and W.~Staton,
Proof of a conjecture of Bollob\'as on nested cycles,
\emph{J. Combin. Theory Ser. B} \textbf{66} (1996), 38--43.

\bibitem{Dirac}
G.~A.~Dirac, Some theorems on abstract graphs,
\emph{Proc. London Math. Soc.} (3) \textbf{2} (1952), 69--81.

\bibitem{E}
P.~Erd\H{o}s,
\href{https://users.renyi.hu/~p_erdos/1976-36.pdf}{Problems and results in graph theory and combinatorial analysis},
in \emph{Proceedings of the Fifth British Combinatorial Conference}
(Aberdeen, 1975), Congr. Numer. \textbf{XV}, Utilitas Math.,
Winnipeg, 1976, 169--192.

\bibitem{EG}
P.~L.~Erd\H{o}s and E.~Gy\H{o}ri,
Any four independent edges of a $4$-connected graph are contained in a circuit,
\emph{Acta Math. Hungar.} \textbf{46} (1985), 311--313.

\bibitem{GKL}
D.~K.~Garnick, Y.~H.~Kwong and F.~Lazebnik,
\href{https://doi.org/10.1002/jgt.3190170511}{Extremal graphs without three-cycles or four-cycles},
\emph{J. Graph Theory} \textbf{17} (1993), 633--645.

\bibitem{GKKL}
I.~Gil Fern\'andez, J.~Kim, Y.~Kim and H.~Liu,
\href{https://doi.org/10.1090/bproc/107}{Nested cycles with no geometric crossings},
\emph{Proc. Amer. Math. Soc. Ser. B} \textbf{9} (2022), 22--32.

\bibitem{Jackson}
B.~Jackson, Hamilton cycles in regular $2$-connected graphs,
\emph{J. Combin. Theory Ser. B} \textbf{29} (1980), 27--46.

\bibitem{LLN}
C.~Li, F.~Liu and B.~Ning,
\href{https://arxiv.org/abs/2612.20768}{A cycle through a matching in a highly connected graph},
preprint, arXiv:2612.20768, 2026.

\bibitem{Lov}
L.~Lov\'asz, \emph{Combinatorial Problems and Exercises},
North-Holland, Amsterdam, 1979.

\bibitem{Posa}
L.~P\'osa, Hamiltonian circuits in random graphs,
\emph{Discrete Math.} \textbf{14} (1976), 359--364.

\bibitem{PRS}
L.~Pyber, V.~R\"odl and E.~Szemer\'edi, Dense graphs without $3$-regular subgraphs,
\emph{J. Combin. Theory Ser. B} \textbf{63} (1995), 41--54.

\bibitem{Sanders}
D.~P.~Sanders, On circuits through five edges,
\emph{Discrete Math.} \textbf{159} (1996), 199--215.

\bibitem{WY}
X.~Wang and G.~Yu, A solution to Erd\H{o}s's problem on edge-disjoint
cycles, preprint, \href{https://hexagonmath.org/2612.05410v1}{Hexagon
2612.05410v1}, 21 December 2026.

\bibitem{WM}
M.~E.~Watkins and D.~M.~Mesner, Cycles and connectivity in graphs,
\emph{Canad. J. Math.} \textbf{19} (1967), 1319--1328.

\bibitem{YLDZ}
Y.~Yang, X.~Lin, G.~Dong and Y.~Zhao,
Extremal graphs without three-cycles, four-cycles or five-cycles,
\emph{Util. Math.} \textbf{66} (2004), 249--265.
\end{thebibliography}
\end{document}